\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathrsfs}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{booktabs,longtable,array,calc}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{inkblue}{HTML}{183B59}
\hypersetup{colorlinks,allcolors=inkblue,
  pdftitle={Ground-state energy scaling and coupling limits for a trapped one-dimensional Fermi gas},
  pdfauthor={Xiuzhi Yang},
  pdfsubject={The Ma--Yang scaling and coupling-limit conjectures}}
\allowdisplaybreaks[2]
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newtheorem*{maintheorem}{Main theorem}

\title{Ground-State Energy Scaling and Coupling Limits\\
for a Trapped One-Dimensional Fermi Gas}
\author{Xiuzhi Yang}
\date{30 November 2026}

\begin{document}
\maketitle
\enlargethispage{\baselineskip}

\begin{abstract}
We study the ground-state energy of spin-\(\tfrac12\) fermions with contact
interactions in a one-dimensional harmonic trap. When the interaction
strength is \(g=t\sqrt N\) and the total-spin fraction tends to \(b\),
the ground-state energy divided by \(N^2\) converges for every fixed
\(t\in\mathbb R\) and \(b\in[0,\tfrac12]\). The limit is a density
variational problem in which the local energy is the canonical
thermodynamic energy density of the homogeneous gas. We determine
the zero-coupling value, the fully polarized value, and the limits at
strong repulsion and strong attraction. A sharp two-species contact
inequality determines the attractive coefficient and yields a remainder
bounded uniformly in the spin fraction. The spectral step derives the
physical support from the invariant Heckman--Opdam transform rather
than taking nonsymmetric Bethe-ansatz completeness as an input.
\end{abstract}

\section{Introduction and main result}\label{introduction}
Ma and Yang \cite[Eqs.~(7)--(14)]{MaYang} asked whether the ground-state
energy in a fixed total-spin sector has an \(N^2\) scaling limit for
couplings proportional to \(\sqrt N\), and predicted its behavior at
strong repulsion and strong attraction. The balanced conjecture is the
case \(b=0\); the second conjecture covers nonzero spin fractions.
Wang and Ma \cite{WangMa} subsequently studied the attractive trapped gas.
Here we derive the density variational formula directly from the
physical contact-form Hamiltonian. We treat both interaction signs in
the same scaling limit and use a separate sharp spectral bound for the
strong-attraction coefficient.

In oscillator units the Hamiltonian is
\[
H_{N,g}=\sum_{i=1}^N
\left(-\tfrac12\partial_{x_i}^2+\tfrac12 x_i^2\right)
+g\sum_{1\le i<j\le N}\delta(x_i-x_j).
\]
It acts on antisymmetric spinor wave functions; the contact terms
are defined by traces of the quadratic-form domain. Write \(E_{N,J}(g)\)
for the lowest energy at total spin \(J\).

\begin{samepage}
\begin{maintheorem}
Let \(J_N\) be an admissible total spin for \(N\) spin-\(\tfrac12\)
particles and suppose \(J_N/N\to b\in[0,\tfrac12]\).
For every fixed real \(t\),
\[
 \lim_{N\to\infty}N^{-2}E_{N,J_N}(t\sqrt N)
 = f_b(t)=F_t\bigl(\tfrac12+b,\tfrac12-b\bigr),
\]
where \(F_t\) is the variational problem \eqref{eq:1.2}, with the
homogeneous canonical energy density \(e_t\).
The limit does not depend on the choice of sequence \(J_N\). Moreover,
\[
 f_b(0)=\tfrac14+b^2,\qquad
 f_{1/2}(t)=\tfrac12,\qquad
 \lim_{t\to+\infty}f_b(t)=\tfrac12.
\]
There is an absolute constant \(C\) such that for all \(a\ge1\) and
\(b\in[0,\tfrac12]\),
\[
 0\le f_b(-a)+\tfrac{a^2}{4}(\tfrac12-b)\le C.
\]
In particular \(a^{-2} f_b(-a)\to-\tfrac14(\tfrac12-b)\) uniformly in \(b\).
\end{maintheorem}
\end{samepage}

\paragraph{Scope.}
The theorem treats the scaling and endpoint assertions of
\cite[Eqs.~(7)--(14)]{MaYang}. It does not assert the specific
finite-particle remainder range discussed in \cite[Eq.~(6)]{MaYang},
interchange of the scaling limit with differentiation in
\cite[Eq.~(15)]{MaYang}, or the Thomas--Fermi slope calculation.

\paragraph{Structure of the proof.}
The section \emph{\nameref{proof-of-the-scaling-limit-theorem}} constructs the homogeneous
energy density and applies sliding Fock-space localization in the trap.
The contact contribution is retained exactly after translation averaging,
including for attractive coupling. The repulsive endpoint uses a
fixed-cell hard-core limit and control of large occupations. The attractive
bound uses the invariant Heckman--Opdam isometry and type-\(A\) residual
classification \cite{HeckmanOpdam,HeckmanOpdamErratum}; Appendix~F derives
the full physical spectral realization and the two-species projection.
Appendix~G supplies independent direct checks for one minority particle
and for two particles of each species. The sharp contact bound and a
separated-dimer trial state then give the uniform attractive remainder.
The auxiliary symbolic checks do not replace the spectral proof.

{\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.5em}}
\makeatother
\tableofcontents
}

\section{The scaling limit}\label{proof-of-the-scaling-limit-theorem}

\subsection{1. Model and statement}\label{model-and-statement}

For nonnegative integers \(n_+,n_-\), let \(N=n_++n_-\) and consider
functions antisymmetric separately in the two species. Write

\[
H_{n_+,n_-}(g)=\frac12\sum_{i=1}^{N}(-\partial_{x_i}^2+x_i^2)+gD,
\qquad
D=\sum_{i=1}^{n_+}\sum_{j=1}^{n_-}\delta(x_i-y_j).
\]

The contact term between particles of the same species is zero. Delta
interactions are defined by their trace quadratic forms. Finite-particle
trace inequalities imply that these forms are infinitesimally form
bounded relative to the kinetic form, hence define closed semibounded
forms for every real \(g\). Denote the ground energy by
\(E_{n_+,n_-}(g)\).

\textbf{Theorem.} Fix \(t\in\mathbb R\) and suppose
\(n_{\sigma,N}/N \to  p_{\sigma}\), with \(p_++p_-=1\). Then

\[
\lim_{N\to\infty}\frac{E_{n_{+,N},n_{-,N}}(t\sqrt N)}{N^2}
=F_t(p_+,p_-),
\tag{1.1}\label{eq:1.1}
\]

where

\[
F_t(p_+,p_-)=\inf_{\substack{r_\sigma\geq0\\\int_{\mathbb R}r_\sigma=p_\sigma}}
\int_{\mathbb R}\left[e_t(r_+(y),r_-(y))+\frac{y^2}{2}(r_+(y)+r_-(y))\right]dy.
\tag{1.2}\label{eq:1.2}
\]

The admissible profiles have finite cubic integral and second moment.
The homogeneous energy density \(e_t\) is defined and proved to be the
canonical thermodynamic energy density below. Formula \eqref{eq:1.2} is therefore
a conclusion, not an assumption of local density approximation.

For total spin \(J\), the Lieb--Mattis ordering identifies \(E_J\) with
the minimum in \(S_z=J\), whose species numbers are \(N/2+J\) and
\(N/2-J\). Thus \eqref{eq:1.1} proves the scaling-limit existence assertion with
\(p_+=1/2+b\), \(p_-=1/2-b\). One may use the established spin-ordering
theorem for this identification. Appendix B also explains it using
positivity of the fixed-population ground state. The two-population
limit theorem itself does not use spin ordering.

\subsection{2. Elementary stability and finite-box
estimates}\label{elementary-stability-and-finite-box-estimates}

Let \(T\) denote the kinetic energy, and \(m=\min(n_+,n_-)\). On the
full line or a Dirichlet interval, the elementary stability lemma is

\[
T-aD\geq(1-\theta)T-\frac{18a^2m}{\theta},
\qquad a\geq0,\quad 0<\theta<1.
\tag{2.1}\label{eq:2.1}
\]

It is valid as a quadratic-form inequality for arbitrary correlated
states. Its proof fixes the minority positions, brackets the majority
one-body operator into cells containing one impurity each, bounds its at
most one negative eigenvalue per cell by \(-2a^2/\alpha-a/d\), and uses
the minority Hardy inequality

\[
T_-\geq\frac14\left\langle\sum_{i<j}(y_i-y_j)^{-2}\right\rangle.
\]

The resulting inverse-gap term is absorbed by

\[
\frac{\beta}{4s^2}-\frac{4a}{s}\geq-\frac{16a^2}{\beta}.
\]

Taking \(\alpha=\beta=\theta\) yields \eqref{eq:2.1}. The full derivation is
given in Appendix A. Dirichlet intervals inherit \eqref{eq:2.1} by zero
extension. No Bethe ansatz, thermodynamic limit, or classical stability
of an attractive potential is being assumed.

Let \(B_t(n_+,n_-;L)\) be the homogeneous ground energy in an interval
of length \(L\) with Dirichlet boundary conditions. Let \(c=\pi^2/6\)
and \(t_-=\max(-t,0)\). The free Dirichlet eigenvalues give

\[
B_t(n_+,n_-;L)\geq
(1-\theta)\frac{c}{L^2}(n_+^3+n_-^3)-\frac{18t_-^2}{\theta}\min(n_+,n_-).
\tag{2.2}\label{eq:2.2}
\]

There is also an upper bound independent of \(t\): the determinant of
the first \(N\) spinless Dirichlet eigenfunctions is an admissible
spatial state in every population sector and vanishes on every collision
hyperplane. Hence

\[
B_t(n_+,n_-;L)\leq\frac{\pi^2}{2L^2}\sum_{k=1}^{N}k^2.
\tag{2.3}\label{eq:2.3}
\]

For \(N=0\) set the energy to zero.

For disjoint adjacent intervals, extending Dirichlet states by zero and
taking their fermionic product gives the exact subadditivity inequality

\[
B_t(n+n';L+L')\leq B_t(n;L)+B_t(n';L').
\tag{2.4}\label{eq:2.4}
\]

Cross-cell delta interactions vanish. These statements also apply to
approximate minimizers if an attained minimum is not used.

\subsection{3. Finite-cell envelope}\label{define-the-cell-envelope-before-asserting-a-thermodynamic-limit}

For \(r=(r_+,r_-) \in [0,\infty)^2\), define

\[
e_t(r)=\inf\left\{\sum_{j=1}^{k}\lambda_j\frac{B_t(n^j;L_j)}{L_j}:
\lambda_j\geq0,\quad\sum_j\lambda_j=1,\quad
\sum_j\lambda_j\frac{n^j}{L_j}=r\right\}.
\tag{3.1}\label{eq:3.1}
\]

Only finite mixtures are used. Lengths are arbitrary positive real
numbers; particle counts are nonnegative integer vectors. Any
nonnegative density is representable, for instance by mixing
pure-species cells. Thus the infimum is over a nonempty set. The
function is convex directly by concatenating mixtures.

Jensen's inequality applied to \eqref{eq:2.2}, together with

\[
\sum_j\lambda_j\min(r^j_+,r^j_-)\leq\min(r_+,r_-),
\]

gives

\[
e_t(r)\geq(1-\theta)c(r_+^3+r_-^3)
-\frac{18t_-^2}{\theta}\min(r_+,r_-).
\tag{3.2}\label{eq:3.2}
\]

Pure-species cells at density \(r_++r_-\), taken large, give

\[
e_t(r)\leq c(r_++r_-)^3.
\tag{3.3}\label{eq:3.3}
\]

Indeed the free single-species Dirichlet energy per length approaches
\(c \rho^3\); mixing its two species with weights
\(r_{\sigma}/(r_++r_-)\) has exactly the required density vector.
Consequently \(e_t\) is finite everywhere and continuous in the positive
quadrant by elementary convex analysis.

On the axes,

\[
e_t(r,0)=e_t(0,r)=cr^3.
\tag{3.4}\label{eq:3.4}
\]

To see continuity at an axis, use \eqref{eq:3.2} with
\(\theta=\sqrt{\min(r_+,r_-)}\) when that minimum is small, and use
\eqref{eq:3.3} above. Both bounds tend to the same value as one density tends to
zero with the other fixed. At the origin the same estimates apply, or
take \(\theta=1/2\). This continuity is uniform for \(t\) in a compact
interval and densities in a bounded set.

For each fixed density, \(e_t(r)\) is concave in \(t\): express each
finite-box ground energy as an infimum of affine quadratic-form
expectations, and then take the infimum over mixtures. It is finite by
\eqref{eq:3.2}--\eqref{eq:3.3}, so it is continuous in \(t\). Concavity and the locally
uniform bounds make this continuity locally uniform in interior density
variables. Together with the axis estimates, \(e_t(r)\) is jointly
continuous on \(\mathbb R\times[0,\infty)^2\). It has cubic growth above
and a uniform cubic-minus-linear lower bound on compact coupling
intervals.

A crucial exact inequality, immediate from the one-element mixture in
\eqref{eq:3.1}, is

\[
B_t(n;L)\geq L e_t(n/L).
\tag{3.5}\label{eq:3.5}
\]

This inequality already suffices for the trap lower bound. No
finite-size convergence rate or Neumann boundary comparison is required.

\subsection{4. The cell envelope equals the canonical thermodynamic
limit}\label{the-cell-envelope-equals-the-canonical-thermodynamic-limit}

We prove that for every sequence \(L \to  \infty\) and integer vectors
\(n(L)/L \to  r\),

\[
\frac{B_t(n(L);L)}{L}\longrightarrow e_t(r).
\tag{4.1}\label{eq:4.1}
\]

The lower bound follows from \eqref{eq:3.5} and continuity.

Suppose first that both components of \(r\) are positive. Fix
\(\delta \in (0,1)\) and choose a finite mixture in \eqref{eq:3.1} with mean
\((1-\delta)r\) and energy at most \(e_t((1-\delta)r)+\delta\). For each
of its cells use

\[
k_j(L)=\left\lfloor\frac{(1-\delta)L\lambda_j}{L_j}\right\rfloor
\]

copies. The occupied total length is \((1-\delta)L+O(1)\); the particle
vector used is \((1-\delta)^2rL+O(1)\). Since \(n(L)/L \to  r\), the
leftover vector is nonnegative for all sufficiently large \(L\). It
equals \((2\delta-\delta^2)rL+o(L)\), and the available leftover
interval has length \(\delta L+O(1)\).

Place exactly these leftover particles into this spare interval, using
\eqref{eq:2.3}. Their density is bounded for fixed \(\delta\), and, after
\(L \to  \infty\), remains bounded independently of sufficiently small
\(\delta\). Consequently the spare energy divided by \(L\) is
\(O(\delta)\) with a constant depending on \(r\) but not on small
\(\delta\) or on \(t\). Subadditivity gives

\[
\limsup_{L\to\infty}\frac{B_t(n(L);L)}{L}
\leq(1-\delta)\big[e_t((1-\delta)r)+\delta\big]+O(\delta).
\]

Send \(\delta \to  0\) and use continuity.

If one limiting species density is zero, \eqref{eq:2.3} gives the matching upper
bound \(c(r_++r_-)^3\), equal to \eqref{eq:3.4}; \eqref{eq:3.5} gives the lower bound. The
same argument includes \(r=0\). This completes \eqref{eq:4.1}, including all
canonical rounding issues and all real couplings.

\subsection{5. Exact conversion of the Ma--Yang scaling to a slow
trap}\label{exact-conversion-of-the-mayang-scaling-to-a-slow-trap}

Put \(z_i=\sqrt{N}x_i\). The corresponding unitary dilation gives
exactly

\[
\frac1N U H_{n_+,n_-}(t\sqrt N)U^{-1}
=K_N(t):=T_z+tD_z+\sum_{i=1}^{N}\frac{z_i^2}{2N^2}.
\tag{5.1}\label{eq:5.1}
\]

Therefore the quantity in \eqref{eq:1.1} is
\(N^{-1}\inf\operatorname{spec}K_N(t)\). The new coupling is fixed; the
trap changes on length \(N\); the density is of order one.

\subsection{6. Trap upper bound}\label{trap-upper-bound}

Take a bounded, compactly supported step profile \(r\) with the required
masses. Subdivide its support into finitely many disjoint intervals in
the macroscopic coordinate \(y=z/N\). In each physical interval of
length \(N \ell_j\), put integer species counts whose total over cells
is exactly \(n_{\sigma,N}\) and whose local densities converge to the
prescribed step values. Such counts are obtained by rounding and placing
the \(o(N)\) correction into cells containing a positive limiting amount
of that species. If a limiting species mass is zero but its finite-N
count is nonzero, put its \(o(N)\) particles into any designated
positive-length cell; the zero-density case of \eqref{eq:4.1} covers that cell.

Use a product of homogeneous Dirichlet cell ground states and extend
each factor by zero. Antisymmetrization over disjoint spatial supports
preserves the sum of the cell energies; cross-cell contact interactions
are zero. Replace the trap in each cell by its supremum. The canonical
limit \eqref{eq:4.1} then gives the corresponding upper Darboux sum of \eqref{eq:1.2}.

Refine the macroscopic partition. Bounded compactly supported step
profiles suffice to approximate the infimum. For an admissible profile,
first truncate to a bounded interval and cap each component. Choose a
fixed bounded nonnegative compactly supported function \(\phi\) of
integral one, and add to each component its lost mass times \(\phi\).
The resulting profiles have exactly the prescribed masses and converge
to the original profile as the cutoffs are removed. Bounds \eqref{eq:3.2}--\eqref{eq:3.3},
with a fixed parameter in \eqref{eq:3.2}, bound the absolute local energy by a
constant times the cubic and linear densities. The approximating
densities are dominated by the original density plus \((p_++p_-)\phi\);
the potential terms are dominated by the original second-moment density
plus a compactly supported integrable function. Dominated convergence
and continuity of \(e_t\) give convergence of the full energy. Now
replace each bounded profile by its componentwise averages on a finite
interval partition. Both masses are preserved exactly; Jensen's
inequality bounds its local energy from above by the original local
energy, and the potential oscillation on each cell vanishes with the
mesh. Take the particle-number limit for each fixed partition, then
remove these approximations. This proves \eqref{eq:6.1}.

\[
\limsup_{N\to\infty}\frac{\inf\operatorname{spec}K_N(t)}N\leq F_t(p).
\tag{6.1}\label{eq:6.1}
\]

\subsection{7. Sliding smooth Fock localization: the all-sign
identity}\label{sliding-smooth-fock-localization-the-all-sign-identity}

Fix \(\epsilon \in (0,1/4)\). Choose a real smooth partition \(\chi_j\)
of the line satisfying \(\sum_j\chi_j^2=1\), where the unscaled base
cells have length one, the support of each \(\chi_j\) has length
\(a_{\epsilon}=1+2\epsilon\), and the transition layers have width
\(O(\epsilon)\). The translates can be arranged as
\(\chi_j(u)=\chi(u-j)\), with at most two functions nonzero at each
point. Standard sine/cosine interpolation at cell boundaries gives such
a partition.

For physical base-cell length \(\ell\) and shift \(s \in [0,\ell]\), set

\[
\chi_{j,s}(z)=\chi((z-s)/\ell-j).
\]

Then

\[
\sum_j|\chi_{j,s}'(z)|^2\leq\frac{C}{\epsilon^2\ell^2}.
\tag{7.1}\label{eq:7.1}
\]

Averaging a full translation period gives a constant independent of
\(z\):

\[
\frac1\ell\int_0^\ell\sum_j\chi_{j,s}(z)^4ds=q_\epsilon,
\qquad q_\epsilon=\int_{\mathbb R}\chi(u)^4du=1-O(\epsilon)>0.
\tag{7.2}\label{eq:7.2}
\]

The map \(f \to  (\chi_{j,s}f)_j\) is a one-body isometry. Its fermionic
second quantization, independently for the two species, is an isometry
into a tensor product of cell Fock spaces. Equivalently, multiply the
wave function by a product of one cutoff for each particle, sum over all
cell assignments, and group particles with the same cell label; the sum
of the squared product cutoffs is one. The wave function remains
antisymmetric within each species in each cell. It preserves each total
species number exactly. For any state, its localized expectation of the
sum of cell kinetic energies is the original kinetic energy plus the IMS
term. Its localized expectation of the sum of same-cell contact forms is

\[
\int_{\mathbb R}\sum_j\chi_{j,s}(z)^4\rho_{+-}^{(2)}(z,z)dz.
\tag{7.3}\label{eq:7.3}
\]

The density is normalized by

\[
\int\rho_{+-}^{(2)}(x,y)\,dx\,dy=n_+n_-,
\qquad D[\Psi]=\int\rho_{+-}^{(2)}(z,z)\,dz.
\]

Expectations of the cell operators are taken in the localized Fock-space
image of the original state. Its occupation blocks are subnormalized;
their traces are probability weights summing to one. The local
variational bound is applied to each normalized nonzero block and then
multiplied by its weight. Every block preserves the original total
counts.

Thus choose the cell coupling

\[
t_\epsilon=t/q_\epsilon.
\]

After averaging over \(s\), the sum of localized interactions is
\textbf{exactly} \(tD\), for either sign of \(t\). The
external-potential sum is exact before averaging because
\(\sum_j\chi_j^2=1\). Consequently

\[
\langle K_N(t)\rangle
=\frac1\ell\int_0^\ell\left\langle\sum_jK_{j,s}(t_\epsilon)\right\rangle ds
-\mathrm{IMS},
\qquad
0\leq\mathrm{IMS}\leq\frac{CN}{\epsilon^2\ell^2}.
\tag{7.4}\label{eq:7.4}
\]

Each localized wave function vanishes at the endpoints of its support
interval, so its local kinetic form has Dirichlet conditions. Formula
\eqref{eq:7.4} is first checked on smooth finite-particle wave functions and then
extended by form continuity. It avoids discarding any attractive
cross-cell interaction: the translation average and modified coupling
account for that interaction exactly.

\subsection{8. Trap lower bound}\label{trap-lower-bound}

Take \(\ell=\delta N\). The support intervals have length
\(a_{\epsilon} \delta N\). Let \(v_{j,s}\) be the infimum of
\(V(y)=y^2/2\) on the corresponding macroscopic support interval. In a
fixed local occupation sector, \eqref{eq:3.5} gives

\[
K_{j,s}(t_\epsilon)\geq
 a_\epsilon\delta N\,e_{t_\epsilon}\left(\frac{n_{j,+}}{a_\epsilon\delta N},\frac{n_{j,-}}{a_\epsilon\delta N}\right)
+v_{j,s}(n_{j,+}+n_{j,-}).
\tag{8.1}\label{eq:8.1}
\]

The localized state is a superposition or mixture of occupation sectors,
but every sector has the original exact total species numbers. Therefore
one may minimize the right side over those occupation numbers.

Represent each occupation configuration by a step profile on the
\textbf{disjoint base cells}, of macroscopic length \(\delta\), with
values \(r_{j,\sigma}=n_{j,\sigma}/(\delta N)\). Its masses are
precisely \(p_{\sigma,N}\). For \(0<\eta<1\), points in a base cell and
its enlarged support differ by at most \(a_{\epsilon} \delta\), so

\[
v_{j,s}\geq(1-\eta)V(y)-\frac{a_\epsilon^2\delta^2}{2\eta}
\]

for every \(y\) in that base cell. Combining \eqref{eq:7.4} and \eqref{eq:8.1}, dividing
by \(N\), and enlarging the set of step profiles to all admissible
profiles gives

\[
\frac{\inf\operatorname{spec}K_N(t)}N\geq
\mathcal F(t_\epsilon,a_\epsilon,1-\eta;p_N)
-\frac{a_\epsilon^2\delta^2}{2\eta}
-\frac{C}{\epsilon^2\delta^2N^2},
\tag{8.2}\label{eq:8.2}
\]

where

\[
\mathcal F(u,a,c;p)=\inf_{\int r_\sigma=p_\sigma}
\int_{\mathbb R}\left[a\,e_u(r_+/a,r_-/a)+c\frac{y^2}{2}(r_++r_-)\right]dy.
\tag{8.3}\label{eq:8.3}
\]

This bound does not require compact support of the many-body state. The
cubic lower bound and confining potential make the sum over infinitely
many cells well defined from below; one can first truncate the cell set
and then pass by monotone control after adding a uniform linear
lower-bound correction.

\subsection{9. Exact scaling and continuity close the
limit}\label{exact-scaling-and-continuity-close-the-limit}

No variable-integrand compactness theorem is needed. Scaling the
homogeneous interval gives exactly

\[
B_t(n;L/\lambda)=\lambda^2B_{t/\lambda}(n;L).
\]

Applying this identity to the cell mixtures in both directions gives

\[
e_t(\lambda r)=\lambda^3e_{t/\lambda}(r),\qquad\lambda>0.
\tag{9.1}\label{eq:9.1}
\]

For the functional \eqref{eq:8.3}, make the mass-preserving substitution

\[
y=\beta x,\qquad r(y)=s(x)/\beta,\qquad
\beta=a^{-1/2}c^{-1/4}.
\]

Using \eqref{eq:9.1}, the local-energy coefficient is \((a\beta)^{-2}\), while
the trap coefficient is \(c \beta^2\); both equal \(\sqrt{c}/a\).
Therefore

\[
\mathcal F(u,a,c;p)=\frac{\sqrt c}{a}
F_{\sqrt a\,c^{-1/4}u}(p).
\tag{9.2}\label{eq:9.2}
\]

We now prove the required continuity of \(F\). The elementary spinless
variational identity

\[
\inf_{\substack{r\geq0\\\int r=P}}\int_{\mathbb R}
\left[k\frac{\pi^2}{6}r(y)^3+\frac{y^2}{2}r(y)\right]dy
=\frac{\sqrt k}{2}P^2
\tag{9.3}\label{eq:9.3}
\]

follows by the Euler multiplier (the minimizer is a semicircle), or by
integrating the pointwise Legendre inequality. Inserting the bounds
\eqref{eq:3.2}--\eqref{eq:3.3} and using \(\int\min(r_+,r_-)\le\min(p_+,p_-)\) gives

\[
\frac{\sqrt{1-\theta}}2(p_+^2+p_-^2)
-\frac{18t_-^2}{\theta}\min(p_+,p_-)
\leq F_t(p)\leq\frac12(p_++p_-)^2.
\tag{9.4}\label{eq:9.4}
\]

For fixed \(t\), \(F_t\) is convex in \(p\): mix two admissible density
profiles and use convexity of \(e_t\). It is finite, so it is continuous
in the interior of the nonnegative quadrant. For fixed \(p\), it is
concave in \(t\): each profile energy is concave in \(t\), and an
infimum of concave functions is concave. The bounds \eqref{eq:9.4} imply
finiteness, hence continuity in \(t\).

These continuities are joint. On a compact rectangle strictly inside the
positive density quadrant, convexity in each mass coordinate and
concavity in \(t\), together with bounds \eqref{eq:9.4} on a slightly larger
rectangle, bound all coordinate difference quotients uniformly. Thus
\(F\) is locally Lipschitz there. On an axis, \eqref{eq:9.4}, with \(\theta\)
tending to zero after the minority mass, squeezes \(F_t(p)\) to
\(p_+^2/2\) or \(p_-^2/2\); the squeeze is uniform for \(t\) in compact
intervals and majority masses in bounded sets. At the origin, first fix
\(\theta=1/2\) in the lower bound. This proves joint continuity on the
whole domain. In particular,

\[
F_t(P,0)=F_t(0,P)=\frac12P^2.
\tag{9.5}\label{eq:9.5}
\]

In \eqref{eq:8.2}, first let \(N \to  \infty\) with \(\epsilon,\delta,\eta\)
fixed and use \eqref{eq:9.2} and joint continuity for \(p_N \to  p\). Next let
\(\delta \to  0\), then \(\eta \to  0\), and finally
\(\epsilon \to  0\). Since \(q_{\epsilon} \to  1\) and
\(a_{\epsilon} \to  1\), the exact identity \eqref{eq:9.2} proves

\[
\liminf_{N\to\infty}\frac{\inf\operatorname{spec}K_N(t)}N\geq F_t(p).
\tag{9.6}\label{eq:9.6}
\]

Together with \eqref{eq:6.1} and the exact dilation \eqref{eq:5.1}, this proves \eqref{eq:1.1} for
every real \(t\).

\subsection{10. Zero coupling and full
polarization}\label{zero-coupling-and-full-polarization}

At zero coupling, each spin species fills the harmonic-oscillator levels
independently. Since the one-particle energies are \(k+1/2\),

\[
E_{n_+,n_-}(0)
=\sum_{k=0}^{n_+-1}(k+1/2)+\sum_{k=0}^{n_--1}(k+1/2)
=\frac{n_+^2+n_-^2}{2}.
\]

Thus \(F_0(p_+,p_-)=(p_+^2+p_-^2)/2\), and

\[
f_b(0)=\frac14+b^2.
\]

In the fully polarized sector, antisymmetry makes every contact trace
zero. Hence \(E_{N,N/2}(g)=N^2/2\) for every real \(g\), and
\(f_{1/2}(t)=1/2\). The joint continuity proved above also covers
sequences with a vanishing minority fraction but a nonzero minority
count.

\section{The strong-repulsion
endpoint}\label{the-strong-repulsion-endpoint}

\subsection{1. Hard-core limit in a fixed Dirichlet
box}\label{hard-core-limit-in-a-fixed-dirichlet-box}

For fixed finite occupation \(n=(n_+,n_-)\) and fixed length \(L_0\),

\[
B_t(n;L_0)\uparrow G_{L_0}(n_++n_-)
:=\frac{\pi^2}{2L_0^2}\sum_{k=1}^{n_++n_-}k^2
\qquad (t\to+\infty).
\tag{R.1}\label{eq:R.1}
\]

Monotonicity is immediate from the nonnegative contact form, and the
completely antisymmetric spatial determinant supplies the upper bound
\(G\). For a sequence of near minimizers, the kinetic energy is
uniformly bounded and the contact expectation is at most \((G+o(1))/t\).
Compactness of the bounded-box \(H^1\) embedding gives a strongly
\(L^2\) convergent subsequence. The same subsequence converges weakly in
\(H^1\). Continuity of each collision trace map therefore gives weak
trace convergence. Every unlike-species trace norm tends to zero because
its square is bounded by the contact expectation, while equal-species
traces vanish by antisymmetry. Hence every collision trace of the limit
is zero. Strong compactness of the trace map is not required.

Restrict that limit to each chamber defined by a strict ordering of all
particle coordinates. Its boundary values vanish on collisions and on
the outer walls. The Dirichlet kinetic energy in one such chamber has
bottom \(G\): antisymmetric reflection of any chamber test function
gives a spinless fermionic test function on the cube with identical
Rayleigh quotient, and restriction of the free fermion determinant gives
the reverse bound. Thus the limiting kinetic energy is at least \(G\);
weak lower semicontinuity proves \eqref{eq:R.1}. This also covers the
single-species sectors, where it is an identity for every \(t\).

\subsection{2. Fixed-cell occupation
envelopes}\label{fixed-cell-occupation-envelopes}

For \(z=(z_+,z_-) \in [0,\infty)^2\), define

\[
h_{t,L_0}(z)=\inf\left\{\sum_{n\in\mathbb N^2}\mu_n B_t(n;L_0):
\mu_n\geq0,\ \sum_n\mu_n=1,\ \sum_n\mu_n n=z\right\}.
\tag{R.2}\label{eq:R.2}
\]

Countable mixtures are allowed. The function is finite since a mean can
be represented using the four surrounding lattice points; no equivalence
with a finite-support definition is needed below. For \(t\ge 0\), the
free kinetic lower bound gives

\[
B_t(n;L_0)\geq\frac{c}{L_0^2}(n_+^3+n_-^3).
\tag{R.3}\label{eq:R.3}
\]

Consequently bounded-energy probability measures have uniformly bounded
third moments. Their weak limits preserve first moments. This proves
lower semicontinuity of \(h_{t,L_0}\) and existence of minimizers
whenever needed: use tightness on the discrete occupation space and
Fatou's lemma, with \eqref{eq:R.3} to preserve the means.

For every fixed \(z\),

\[
h_{t,L_0}(z)\uparrow h_{\infty,L_0}(z),
\tag{R.4}\label{eq:R.4}
\]

where the last function is defined by \eqref{eq:R.2} with \(B_t(n;L_0)\) replaced
by \(G_{L_0}(n_++n_-)\). To justify the order of limit and minimization,
take near minimizing measures for any sequence \(t_j \to  \infty\).
Their energies are bounded above by a fixed hard-core trial mixture, so
\eqref{eq:R.3} gives a uniform third-moment bound. Extract a weak limiting
measure with the same means. For each fixed \(T\) and each finite set of
occupations, use \(B_{t_j}\ge B_T\) for large \(j\), then pass to the
limit. Increase the finite set to all occupations and then send
\(T \to  \infty\), using \eqref{eq:R.1} and monotone convergence. This gives the
required lower bound; the upper bound is immediate.

Since \(G_{L_0}(k)\ge c k^3/L_0^2\), Jensen's inequality yields

\[
h_{\infty,L_0}(z)\geq\frac{c}{L_0^2}(z_++z_-)^3.
\tag{R.5}\label{eq:R.5}
\]

No assertion about uniform finite-particle convergence in \eqref{eq:R.1} is
needed; the occupation-moment argument is what makes the passage
rigorous.

\subsection{3. Homogeneous energy density at infinite
repulsion}\label{homogeneous-energy-density-at-infinite-repulsion}

Fix an overlap parameter \(\epsilon \in (0,1/4)\) and a microscopic
base-cell length \(\ell\); let \(a=1+2\epsilon\). Localize a homogeneous
Dirichlet state on \([0,L]\) by the smooth partition from the trap
proof. For \(t\ge 0\), one may use the same coupling \(t\) in each cell,
because the same-cell contact factor \(\sum_j\chi_j^4\) is at most one.
Thus the original energy is bounded below by the sum of localized cell
energies minus \(CN/(\epsilon^2 \ell^2)\).

At most \(K_L=\lceil L/\ell\rceil+3\) cell supports intersect \([0,L]\);
pad with empty cells to have exactly that number. Each support has
length \(a \ell\). Every local occupation configuration, and hence every
mixture of such configurations, has energy at least

\[
K_L h_{t,a\ell}(n/K_L).
\]

Consequently

\[
B_t(n;L)\geq K_L h_{t,a\ell}(n/K_L)-\frac{C(n_++n_-)}{\epsilon^2\ell^2}.
\tag{R.6}\label{eq:R.6}
\]

Let \(L \to  \infty\) with \(n/L \to  r\). Use the already proved
canonical thermodynamic limit, \(K_L/L \to  1/\ell\), and lower
semicontinuity of the occupation envelope. The result is

\[
e_t(r)\geq\frac1\ell h_{t,a\ell}(\ell r)-\frac{C\rho}{\epsilon^2\ell^2}.
\tag{R.7}\label{eq:R.7}
\]

Write \(\rho=r_++r_-\). The density \(e_t(r)\) is nondecreasing in \(t\)
and bounded above by \(c \rho^3\). Let \(t \to  \infty\) in \eqref{eq:R.7}; \eqref{eq:R.4}
and \eqref{eq:R.5} give

\[
\lim_{t\to+\infty}e_t(r)\geq\frac{c}{a^2}\rho^3-\frac{C\rho}{\epsilon^2\ell^2}.
\]

First send \(\ell \to  \infty\) at fixed \(\epsilon\), then
\(\epsilon \to  0\). The matching upper bound proves

\[
\boxed{\displaystyle e_t(r_+,r_-)\uparrow\frac{\pi^2}{6}(r_++r_-)^3.}
\tag{R.8}\label{eq:R.8}
\]

\subsection{4. Trapped energy at infinite
repulsion}\label{trapped-energy-at-infinite-repulsion}

For fixed masses \(p\), take any sequence \(t_j \to  \infty\) and
profiles \(r_j\) with energy within \(1/j\) of \(F_{t_j}(p)\). The bound
\(F_t(p)\le P^2/2\), where \(P=p_++p_-\), together with

\[
e_t(r)\geq c(r_+^3+r_-^3),\qquad t\geq0,
\]

gives uniform \(L^3\) bounds and uniform second moments. Pass to a
weakly convergent \(L^3\) subsequence. The moment bound gives uniform
tightness of the masses, so the limit has the same prescribed masses.

Fix \(T\ge 0\). For large \(j\), \(e_{t_j}\ge e_T\). The integral of the
finite nonnegative convex function \(e_T\) is weakly lower
semicontinuous, and the nonnegative potential term is lower
semicontinuous by compact truncation. Hence

\[
\liminf_j F_{t_j}(p)\geq
\int_{\mathbb R}\left[e_T(r(y))+\frac{y^2}{2}(r_+(y)+r_-(y))\right]dy.
\]

The convex-integral semicontinuity used here is elementary: on a bounded
spatial interval, represent \(e_T\) as a supremum of affine supporting
functions and approximate that supremum by finite maxima; then remove
the interval using nonnegativity. Now send \(T \to  \infty\), using
\eqref{eq:R.8} and monotone convergence. The result is at least the spinless
variational minimum \(P^2/2\). The upper bound already holds for every
\(t\), so

\[
\boxed{\displaystyle \lim_{t\to+\infty}F_t(p_+,p_-)=\frac12(p_++p_-)^2.}
\tag{R.9}\label{eq:R.9}
\]

For the Ma--Yang normalization \(P=1\), this is \(f_b(+\infty)=1/2\) for
every \(b\).

\section{Sharp attractive finite-system
bound}\label{sharp-attractive-finite-system-bound}

\subsection{The contact inequality}\label{the-conclusion}

Let \(n\ge m\ge0\), \(N=n+m\), and let \(\Psi\) be a normalized function
in \(H^1(\mathbb R^N)\), antisymmetric separately in \(n\) coordinates
of one species and \(m\) coordinates of the other. Define

\[
T[\Psi]=\frac12\sum_{j=1}^N\|\partial_j\Psi\|_2^2,
\qquad
D[\Psi]=\sum_{i=1}^n\sum_{j=1}^m\int\delta(x_i-y_j)|\Psi|^2.
\]

Then, for every \(a\ge0\),

\[
\boxed{T[\Psi]-aD[\Psi]\ge-\frac{a^2m}{4}.}
\tag{S.1}\label{eq:S.1}
\]

Equivalently,

\[
\boxed{D[\Psi]^2\le mT[\Psi].}
\tag{S.2}\label{eq:S.2}
\]

The proof combines the physical spectral support theorem below with an
explicit finite-group projection. Appendix F proves the physical support
theorem from the invariant spectral isometry and algebraic propagation
in \cite{HeckmanOpdam}.

\subsection{The physical spectral support
theorem}\label{the-physical-spectral-support-theorem}

Heckman--Opdam \cite[Theorem 1.5 and Remark 3.21]{HeckmanOpdam} supplies the
invariant positive isometry. Appendix F upgrades that input to the
physical support statement needed here, proving each Hilbert-space and
domain step. Surjectivity onto a preassigned parameter space is
unnecessary. The erratum \cite{HeckmanOpdamErratum} concerns attribution and terminology.

\textbf{Theorem P (physical spectral support).} For every \(N\ge1\) and
every \(k<0\), let

\[
\mathscr H_k=-\sum_{i=1}^N\partial_{z_i}^2+2k\sum_{i<j}\delta(z_i-z_j),
\qquad k=-a<0,
\tag{S.3}\label{eq:S.3}
\]

be the selfadjoint operator defined by its closed trace form on
\(H^1(\mathbb R^N)\). For partitions \(q=(q_1,\ldots,q_r)\) of \(N\),
put

\[
\lambda_{j,s}=i\nu_j+a\left(s-\frac{q_j+1}{2}\right),
\qquad 1\le s\le q_j,\quad \nu_j\in\mathbb R.
\tag{S.4}\label{eq:S.4}
\]

There exists a \(W=S_N\)-equivariant isometry

\[
\mathcal U:L^2(\mathbb R^N)\longrightarrow
\bigoplus_q\int^{\oplus}
\left(U(\lambda(q,\nu),k)\otimes\mathcal M_{q,\nu}\right)d\mu_q(\nu),
\tag{P.1}\label{eq:P.1}
\]

with nonnegative measures and trivial \(W\)-action on the multiplicity
spaces. The action on the source is ordinary coordinate permutation. For
every Borel set \(I\subset\mathbb R\), this isometry satisfies

\[
\mathcal U\mathbf1_I(\mathscr H_k)
=\mathbf1_{\{\varepsilon(q,\nu)\in I\}}\mathcal U,
\qquad
\varepsilon(q,\nu)=-\sum_{j,s}\lambda_{j,s}^2.
\tag{P.2}\label{eq:P.2}
\]

Here \(U(\lambda,k)\) is the irreducible spherical module inside the
joint exponential-polynomial eigenspace \(E(\lambda)\) of \cite[Section 2]{HeckmanOpdam}. Neither surjectivity in \eqref{eq:P.1} nor an exact multiplicity formula is
required. It is also enough to replace the displayed fibers by invariant
subspaces with the same permutation-type inclusion used below.

\textbf{Proof.} Appendix F gives the construction. The first-order
differential-reflection generators are closed on full directional
Sobolev domains. Smooth approximation proves commutation of their
groups. Gaussian averaging identifies their quadratic center with the
actual contact-form heat semigroup. On every bounded energy band,
chamber analyticity and common-vertex evaluation prove that spherical
vectors generate the whole physical representation. Compact common graph
cores transfer the invariant isometry to all closed central operators.
Joint central decomposition then gives finite-dimensional positive
fibers, and an explicit matrix-coefficient map embeds each irreducible
physical factor into \(E(\lambda)\) as \(U(\lambda,k)\). These steps
prove \eqref{eq:P.1}--\eqref{eq:P.2}, including possible coincident string centers.

We next compute the permutation types of the actual fibers furnished by
this theorem.

\subsection{The spatial permutation types, including coincident
momenta}\label{the-spatial-permutation-types-including-coincident-momenta}

Let \(W=S_N\), with roots \(e_i-e_j\), \(i<j\), positive chamber
\(z_1>\cdots>z_N\), and adjacent reflections \(s_i\). The graded Hecke
algebra \(\mathbb H_k\) in \cite[Definition 2.2]{HeckmanOpdam} is generated by
polynomial derivative symbols and \(W\), with the cross relations stated
there. Its integral-reflection realization satisfies

\[
Q(s_i,k)e^{(\mu,z)}
=\frac{k}{\mu_i-\mu_{i+1}}e^{(\mu,z)}
+\left(1-\frac{k}{\mu_i-\mu_{i+1}}\right)e^{(s_i\mu,z)}.
\tag{S.5}\label{eq:S.5}
\]

Arrange each cluster in \eqref{eq:S.4} in a contiguous block, with its real
entries increasing. Put

\[
W_q=S_{q_1}\times\cdots\times S_{q_r}.
\]

If \(s_i\) is inside a block, \(\lambda_i-\lambda_{i+1}=-a=k\), so \eqref{eq:S.5}
gives \(Q(s_i,k)e^{(\lambda,z)}=e^{(\lambda,z)}\). Polynomial
derivatives act on this exponential by evaluation at \(\lambda\).

Let \(\mathbb H_q\) be the parabolic subalgebra generated by the full
polynomial algebra and \(W_q\). The exponential therefore defines a
one-dimensional \(\mathbb H_q\)-module \(\mathbb C_\lambda\), on which
\(W_q\) acts trivially. There is a nonzero module map

\[
M_q(\lambda):=\mathbb H_k\otimes_{\mathbb H_q}\mathbb C_\lambda
\longrightarrow E(\lambda),
\qquad h\otimes1\longmapsto h e^{(\lambda,z)}.
\tag{S.6}\label{eq:S.6}
\]

Here \(E(\lambda)\) is the joint constant-coefficient eigenspace used in
\cite[Section 2]{HeckmanOpdam}. It is finite dimensional. That section identifies
\(U(\lambda,k)\) as its unique irreducible submodule. The algebraic
uniqueness can also be checked directly. Every vector of \(E(\lambda)\)
is an analytic exponential-polynomial. In a nonzero Hecke submodule,
some polynomial derivative of a nonzero vector has nonzero value at the
origin. Each \(Q(w,k)\) preserves evaluation at the origin, so averaging
that derivative over \(W\) gives a nonzero vector on the unique
spherical line. Every nonzero submodule therefore contains the cyclic
module \(U(\lambda,k)\); applying the same observation to a submodule of
\(U\) proves irreducibility. Consequently the nonzero image of \eqref{eq:S.6}
contains \(U(\lambda,k)\). The separate physical realization is
established in Appendix F. The uniqueness of the spherical line,
including singular parameters, follows from \cite[Theorem 1.2]{HeckmanOpdam} and
injective propagation.

The polynomial-times-group basis of the graded Hecke algebra, and the
analogous basis for its parabolic subalgebra, give

\[
M_q(\lambda)|_W
\simeq \operatorname{Ind}_{W_q}^{W}\mathbf1.
\tag{S.7}\label{eq:S.7}
\]

Thus

\[
\boxed{U(\lambda,k)|_W\text{ is a subquotient of }
\operatorname{Ind}_{W_q}^{W}\mathbf1.}
\tag{S.8}\label{eq:S.8}
\]

Representations of a finite group over \(\mathbb C\) are semisimple.
Therefore every permutation type of the physical fiber occurs in this
induced permutation module. This inclusion suffices for the energy
bound. It holds also when cluster momenta coincide, so the argument does
not require deletion of exceptional spectral parameters.

The group action is the ordinary spatial permutation action. Indeed, the
propagation map in \cite[equation (2.6)]{HeckmanOpdam} gives directly

\[
(Q(v,k)f)_+=v f_+.
\]

Appendix D provides a second derivation: at distinct cluster momenta,
the inclusion \eqref{eq:S.8} is an equality, obtained by explicitly counting and
exchanging the nonzero exponential terms.

\subsection{Projecting to the physical fermionic
space}\label{projecting-to-the-physical-fermionic-space}

There are two equivalent finite-dimensional checks.

\subsubsection{Direct separate-species
check}\label{direct-separate-species-check}

Let \(K=S_n\times S_m\). The separately antisymmetric sector is the
range of the alternating projection for \(K\). A permutation-module
basis for the induced module in \eqref{eq:S.7} is the set of labeled block
decompositions with block sizes \(q_1,\ldots,q_r\).

If any block has at least three labels, it contains at least two labels
of the same species. Exchanging these labels is an element of \(K\) with
sign \(-1\) that fixes the basis vector. Its alternating projection is
therefore zero. Since this applies to every basis vector, and the
alternating projection is exact on finite-group subquotients, the
physical fiber also vanishes in the separately antisymmetric space
whenever some \(q_j\ge3\).

When all blocks have size one or two, a size-two block can survive only
if it contains one label of each species. The two-element blocks are
disjoint. If their number is \(p\), survival therefore requires

\[
p\le\min(n,m)=m.
\tag{S.9}\label{eq:S.9}
\]

This proves exactly the needed selection rule without assuming that
individual particles have already paired in the original correlated
wavefunction.

\subsubsection{Spin-space check}\label{spin-space-check}

As an independent check of the exclusion rule, attach
\((\mathbb C^2)^{\otimes N}\) and project the combined coordinate-spin
action to its alternating representation. Frobenius reciprocity
identifies the sign multiplicity in the induced module tensor spin space
with the alternating subspace of the spin representation restricted to
\(W_q\), namely

\[
\bigotimes_{j=1}^r\bigwedge^{q_j}\mathbb C^2.
\tag{S.10}\label{eq:S.10}
\]

Every factor with \(q_j>2\) vanishes. Each surviving two-particle factor
is a singlet, using one spin of each kind, so \eqref{eq:S.9} follows in each
fixed-population weight space.

\subsection{The energy and the quadratic-form
bound}\label{the-energy-and-the-quadratic-form-bound}

The arithmetic progression in \eqref{eq:S.4} obeys

\[
\sum_{s=1}^{q}\left(s-\frac{q+1}{2}\right)=0,
\qquad
\sum_{s=1}^{q}\left(s-\frac{q+1}{2}\right)^2
=\frac{q(q^2-1)}{12}.
\]

Thus the spectral energy of \(\mathscr H_{-a}/2\) on the partition fiber
is

\[
\mathcal E(q,\nu)
=\frac12\sum_{j=1}^rq_j\nu_j^2
-\frac{a^2}{24}\sum_{j=1}^rq_j(q_j^2-1).
\tag{S.11}\label{eq:S.11}
\]

In the physical sector only sizes one and two survive. With \(p\)
two-particle clusters, this simplifies to

\[
\mathcal E(q,\nu)
=\frac12\sum_jq_j\nu_j^2-\frac{a^2p}{4}
\ge-\frac{a^2m}{4}.
\tag{S.12}\label{eq:S.12}
\]

Theorem P, equivariance, and \eqref{eq:P.2} transfer this bound to the whole
physical separately antisymmetric sector. The isometry preserves norms
and excludes a missed physical summand; an onto transform is
unnecessary. On that sector the equal-species contact traces are zero,
and therefore

\[
\frac12\mathscr H_{-a}=T-aD.
\]

The operator lower bound extends to its closed quadratic-form domain,
proving \eqref{eq:S.1} for every admissible physical form-domain state. The case
\(a=0\) is immediate. For \(m>0\), taking the supremum of \(aD-a^2m/4\)
over \(a\ge0\) gives \(D^2/m\), proving \eqref{eq:S.2}; for \(m=0\), \(D=0\).

\section{The strong-attraction
endpoint}\label{the-strong-attraction-endpoint}

\subsection{Uniform attractive upper bound from disjoint
dimers}\label{uniform-attractive-upper-bound-from-disjoint-dimers}

There is an absolute constant \(C\) such that for every admissible
\(N,J\) and every \(t\le -1\),

\[
\frac{E_{N,J}(t\sqrt N)}{N^2}
\leq-\frac{m}{4N}t^2+C.
\tag{A}\label{eq:A}
\]

Here is a construction with constants uniform in \(N\) and \(t\).

First consider two opposite-spin particles in the unit interval with
Dirichlet walls. In center and relative coordinates,

\[
R=(x+y)/2,\qquad r=x-y,
\]

one has

\[
-\frac12(\partial_x^2+\partial_y^2)+t\delta(x-y)
=-\frac14\partial_R^2-\partial_r^2+t\delta(r).
\]

The normalized full-line relative bound state is

\[
\phi_t(r)=\sqrt{|t|/2}\,e^{-|t||r|/2},
\qquad e_{\mathrm{rel}}=-t^2/4.
\]

Choose a fixed normalized smooth center function supported in
\(|R|<1/4\) and multiply \(\phi_t\) by a fixed even smooth cutoff
supported in \(|r|<1/4\), equal to one near zero. Normalize. This
symmetric spatial trial function lies strictly inside the unit square.
The center kinetic energy is bounded by an absolute constant. For the
relative cutoff \(\chi\), integration by parts against the exact
relative bound state gives

\[
\frac{\langle\chi\phi_t,(-\partial_r^2+t\delta(r))\chi\phi_t\rangle}
{\|\chi\phi_t\|_2^2}+\frac{t^2}{4}
=\frac{\int |\chi'|^2|\phi_t|^2}{\int\chi^2|\phi_t|^2}.
\]

The denominator is bounded away from zero for \(|t|\ge1\), because
\(\chi=1\) on a fixed neighborhood of zero. The numerator is bounded
uniformly, and decays exponentially as \(|t|\) grows. Hence the
two-particle energy is at most \(-t^2/4+C_0\). The spin state is a
singlet.

Place \(n\) disjoint intervals, each of length \(N^{-1/2}\), centered
symmetrically about zero. Put one such singlet pair in each of \(m\)
cells, and one spin-up particle in the lowest Dirichlet mode in each of
the remaining \(n-m\) cells. Antisymmetrize the resulting Fock product.
Disjoint supports make its norm and energy factorize and eliminate all
intercell contact terms. Every cell state is either a singlet or an up
spin, so the whole state has total spin exactly \((n-m)/2=J\).

Under the cell rescaling, kinetic and contact energies are multiplied by
\(N\), since \(g=t \sqrt{N}\). The pair contribution is at most

\[
mN(-t^2/4+C_0),
\]

and the unpaired contribution is \((n-m)N \pi^2/2\). Every coordinate is
bounded in absolute value by \(n/(2 \sqrt{N})\le \sqrt{N}/2\), so the
total trapping energy is at most \(N^2/8\). This proves \eqref{eq:A}, for example
with \(C=C_0+\pi^2/2+1/8\).

\subsection{A complementary monotonicity
argument}\label{a-complementary-monotonicity-argument}

Taking \(\alpha=\beta=1\) in Appendix A gives \(T-aD\ge-18a^2m\). The
scaling theorem and the independent upper bound \eqref{eq:A} therefore imply, for
every \(a\ge1\),

\[
-18a^2\left(\frac12-b\right)
\le f_b(-a)
\le-\frac{a^2}{4}\left(\frac12-b\right)+C.
\tag{U.1}\label{eq:U.1}
\]

The weaker bounds \eqref{eq:U.1}, available without the sharp spectral estimate,
already show existence and monotonicity of the normalized attractive
limit. The following independent argument records that additional
structure. The change of profile \(r_\sigma(y)=a s_\sigma(ay)\)
preserves both masses and is a bijection of the admissible class.
Consequently

\[
\frac{F_{-a}(p)}{a^2}
=\inf_{\int s_\sigma=p_\sigma}
\int_{\mathbb R}\left[e_{-1}(s(y))
+a^{-4}\frac{y^2}{2}(s_+(y)+s_-(y))\right]dy.
\tag{U.2}\label{eq:U.2}
\]

The right side is nonincreasing in \(a\) and bounded below. Thus

\[
\ell_b:=\lim_{a\to\infty}\frac{f_b(-a)}{a^2}
\quad\hbox{exists},\qquad
-18\left(\frac12-b\right)\le\ell_b
\le-\frac14\left(\frac12-b\right).
\tag{U.3}\label{eq:U.3}
\]

This convergence is uniform in \(b\). Indeed, the pointwise finite limit
is convex in the masses, as the limit of the convex functions
\(F_{-a}(p)/a^2\). On the full unit-mass segment it is continuous in the
interior; symmetry and \eqref{eq:U.3} give continuity at both polarized
endpoints. The finite-\(a\) functions are continuous by Section 9 and
decrease with \(a\). Dini's theorem applies along positive integers, and
monotonicity extends the uniform convergence to all real \(a\to\infty\).
The sharp lower estimate now identifies this limit explicitly, as shown
next.

\subsection{Identification of the attractive
coefficient}\label{identification-of-the-attractive-coefficient}

The sharp finite-system estimate \eqref{eq:S.1}, applied at coupling magnitude
\(a\sqrt N\), and nonnegativity of the harmonic potential give

\[
\frac{E_{N,J}(-a\sqrt N)}{N^2}\ge-\frac{a^2m}{4N}.
\tag{S.13}\label{eq:S.13}
\]

Combining \eqref{eq:S.13} with the uniform trial bound \eqref{eq:A} yields, for every
\(a\ge1\),

\[
0\le\frac{E_{N,J}(-a\sqrt N)}{N^2}+\frac{a^2m}{4N}\le C.
\tag{S.14}\label{eq:S.14}
\]

The constant is independent of \(a\), \(N\), and \(J\). Now use the
already established scaling limit and \(m/N\to1/2-b\). It follows that

\[
0\le f_b(-a)+\frac{a^2}{4}\left(\frac12-b\right)\le C.
\tag{S.15}\label{eq:S.15}
\]

Divide by \(a^2\) and let \(a\to\infty\). This identifies the
coefficient:

\[
\boxed{\displaystyle
\lim_{a\to\infty}\frac{f_b(-a)}{a^2}
=-\frac14\left(\frac12-b\right).}
\tag{S.16}\label{eq:S.16}
\]

The convergence in \eqref{eq:S.16} is uniform over \(b\in[0,1/2]\). At full
polarization the ratio limit is zero, consistently with the exact
identity \(f_{1/2}(t)=1/2\); an asymptotic equivalence to the
identically zero leading term is not asserted.

\clearpage\appendix
\section{A. Proof of minority-proportional
stability}\label{appendix-a.-proof-of-minority-proportional-stability}

\subsection{Statement}\label{statement}

Let \(n \ge  m \ge  0\). On functions antisymmetric separately in
majority coordinates \(x_1,\ldots,x_n\) and minority coordinates
\(y_1,\ldots,y_m\), set

\[
T_x=\frac12\sum_{i=1}^{n}\|\partial_{x_i}\Psi\|_2^2,
\qquad T_y=\frac12\sum_{j=1}^{m}\|\partial_{y_j}\Psi\|_2^2,
\qquad D=\sum_{i=1}^{n}\sum_{j=1}^{m}\int\delta(x_i-y_j)|\Psi|^2.
\]

For normalized wave functions on the full line, every \(a \ge  0\) and
\(\alpha,\beta > 0\) satisfy

\[
\alpha T_x+\beta T_y-aD
\geq-\left(\frac{2}{\alpha}+\frac{16}{\beta}\right)a^2m.
\tag{A.1}\label{eq:A.1}
\]

Consequently, for \(0 < \epsilon < 1\),

\[
T_x+T_y-aD\geq(1-\epsilon)(T_x+T_y)-\frac{18a^2m}{\epsilon}.
\tag{A.2}\label{eq:A.2}
\]

The same inequalities hold with Dirichlet boundary conditions on any
finite interval, by zero extension. When \(m=0\), the contact term
vanishes exactly.

These constants are deliberately nonoptimal. In particular this is not
the sharp binding inequality with coefficient \(1/4\).

\subsection{1. One delta impurity in one
interval}\label{one-delta-impurity-in-one-interval}

Let \(I\) be a finite interval or half-line, let \(z\) be in its
closure, and consider the Neumann quadratic form

\[
h[u]=\frac{\alpha}{2}\int_I|u'|^2-a|u(z)|^2.
\]

Let \(d\) be the longer distance from \(z\) to an endpoint, allowing
\(d=+\infty\). The fundamental theorem of calculus, followed by
averaging over that side, gives

\[
|u(z)|^2\leq d^{-1}\|u\|_2^2+2\|u\|_2\|u'\|_2,
\tag{A.3}\label{eq:A.3}
\]

where \(d^{-1}=0\) if the side is unbounded. For an unbounded side, use
a sequence of points tending to infinity at which \(u\) tends to zero;
this follows from \(u\in H^1\) and \(u\in L^2\).

Completing the square gives

\[
h[u]\geq-\left(\frac{2a^2}{\alpha}+\frac{a}{d}\right)\|u\|_2^2.
\tag{A.4}\label{eq:A.4}
\]

The negative spectral subspace of \(h\) has dimension at most one.
Indeed, any two-dimensional strictly negative form subspace contains a
nonzero vector with \(u(z)=0\), on which the form is nonnegative. Thus
the sum of all negative eigenvalues is bounded below by the right-hand
coefficient in \eqref{eq:A.4}.

\subsection{2. The majority fermions at fixed minority
positions}\label{the-majority-fermions-at-fixed-minority-positions}

Fix strictly ordered positions

\[
y_1<\cdots<y_m.
\]

For \(m \ge  2\), split the full line at \((y_j+y_{j+1})/2\), imposing
Neumann conditions at the cuts. Each cell contains one delta impurity.
The two exterior cells have an unbounded side. Interior cells have
longer side

\[
d_j=\frac12\max(y_j-y_{j-1},y_{j+1}-y_j).
\]

The estimate

\[
\sum_jd_j^{-1}\leq4\sum_{j=1}^{m-1}(y_{j+1}-y_j)^{-1}
\tag{A.5}\label{eq:A.5}
\]

is valid (with room to spare). For \(m=1\), take the single cell to be
the full line; its inverse side length is zero.

Neumann bracketing lowers the one-body majority Hamiltonian. The
antisymmetry in the majority coordinates implies that its many-body
energy is bounded below by the sum of its negative one-body eigenvalues.
This remains true for an arbitrary correlated majority state. If the
conditional state has squared norm \(M(y)\), its one-particle density
matrix satisfies \(0\le\gamma_y\le M(y)I\) and
\(\operatorname{Tr}\gamma_y=nM(y)\). The variational bound is therefore
multiplied by \(M(y)\) before integration in \(y\). This is the
conditional form of the fermionic min-max principle. Combining \eqref{eq:A.4} and
\eqref{eq:A.5}, and then integrating in the minority variables, gives

\[
\alpha T_x-aD\geq
-\frac{2a^2m}{\alpha}
-4a\left\langle\sum_{j=1}^{m-1}(y_{j+1}-y_j)^{-1}\right\rangle.
\tag{A.6}\label{eq:A.6}
\]

All inequalities are quadratic-form inequalities. Conditional majority
wave functions need not be normalized: multiply the fixed-position
operator lower bound by the conditional norm before integrating.
Coincident minority positions form a null set and are also fermionic
nodal hyperplanes.

\subsection{3. Minority fermionic Hardy
inequality}\label{minority-fermionic-hardy-inequality}

On the ordered chamber \(y_1<\ldots<y_m\), define

\[
\Delta(y)=\prod_{i<j}(y_j-y_i),
\qquad A=\frac12\nabla\log\Delta.
\]

The elementary three-index cancellation

\[
\frac1{(y_i-y_j)(y_i-y_k)}+
\frac1{(y_j-y_i)(y_j-y_k)}+
\frac1{(y_k-y_i)(y_k-y_j)}=0
\]

implies

\[
|\nabla\log\Delta|^2=2\sum_{i<j}(y_i-y_j)^{-2},
\qquad
\nabla\cdot A+|A|^2=-\frac12\sum_{i<j}(y_i-y_j)^{-2}.
\]

For smooth compactly supported antisymmetric functions, integration by
parts therefore yields

\[
\int|\nabla\Psi-A\Psi|^2
=\int|\nabla\Psi|^2-
\frac12\int\sum_{i<j}(y_i-y_j)^{-2}|\Psi|^2.
\tag{A.7}\label{eq:A.7}
\]

Collision boundary terms vanish: smooth antisymmetry supplies a linear
zero on every collision wall, so the boundary expression \(A|\Psi|^2\)
tends to zero there. More formally, first prove the identity on smooth
functions compactly supported inside the ordered chamber, then use their
density in the collision-Dirichlet form domain and lower semicontinuity
of the nonnegative singular integral. Restriction of an antisymmetric
\(H^1\) function has zero trace on collision walls. This avoids assuming
regularity at intersections of several walls. The same calculation
applies to Hilbert-space-valued functions of \(y\), with all majority
coordinates as spectator variables.

Nonnegativity of the left side gives

\[
T_y\geq\frac14\left\langle\sum_{i<j}(y_i-y_j)^{-2}\right\rangle
\geq\frac14\left\langle\sum_{j=1}^{m-1}(y_{j+1}-y_j)^{-2}\right\rangle.
\tag{A.8}\label{eq:A.8}
\]

For a finite interval with Neumann outer boundaries, the identity \eqref{eq:A.7}
additionally contains \(-\int_{\partial\Omega}A\cdot\nu\,|\Psi|^2\) on
its right side. At the outer left face, \(A_1 < 0\) and \(n_1=-1\); at
the outer right face, \(A_m>0\) and \(n_m=1\). Thus \(A\cdot\nu\ge0\),
and rearranging the identity only strengthens \eqref{eq:A.8}. This boundary sign
is positive in the resulting lower bound for \(T_y\).

\subsection{4. Combining the bounds}\label{combining-the-bounds}

For every positive gap \(r\),

\[
\frac{\beta}{4r^2}-\frac{4a}{r}\geq-\frac{16a^2}{\beta}.
\tag{A.9}\label{eq:A.9}
\]

Combining \eqref{eq:A.6}, \eqref{eq:A.8}, and \eqref{eq:A.9} gives the slightly stronger bound

\[
\alpha T_x+\beta T_y-aD\geq
-\frac{2a^2m}{\alpha}-\frac{16a^2(m-1)}{\beta}
\]

for \(m \ge  1\). Dropping the positive last correction proves \eqref{eq:A.1},
and taking \(\alpha=\beta=\epsilon\) proves \eqref{eq:A.2}.

\section{B. Identification of the total-spin
sector}\label{appendix-b.-identification-of-the-total-spin-sector}

The main theorem is first proved for fixed populations. To identify it
with the original total-spin problem, one may directly invoke the
Lieb--Mattis ordering cited by Ma and Yang \cite{MaYang,LiebMattis}. The following
positivity argument gives a second explanation specialized to the
harmonic trap.

Let \(n\ge m\), \(J=(n-m)/2\), and restrict the separately antisymmetric
scalar representation to the connected chamber

\[
\Omega=\{x_1<\cdots<x_n,\quad y_1<\cdots<y_m\}.
\]

Restriction to this chamber, multiplied by \(\sqrt{n!m!}\), is a unitary
map from the separately antisymmetric scalar space to the chamber space
with collision-Dirichlet traces. Separately signed extension is its
inverse. The standard isometric identification of the scalar population
space with the spinful fixed-\(S_z\) space preserves inner products and
the spin-independent Hamiltonian. The overlap argument below therefore
takes place in a single Hilbert space.

Same-species walls have Dirichlet traces. Unlike-species coincidence
surfaces carry finite real delta forms, and do not disconnect the form
domain. The harmonic potential is confining. The positivity-improving
Schrödinger semigroup on this chamber therefore has a simple strictly
positive ground state for every finite real coupling. This standard
positivity fact can be obtained from the killed Brownian-motion
Feynman-Kac formula with local-time weights on the unlike-species
collision planes: all finite real coupling weights are positive.
Fixed-particle trace bounds control these weights and the closed form.

In the fixed \(S_z=J\) sector, the Hamiltonian commutes with \(S^2\).
Simplicity implies that its ground state has definite total spin. At
zero interaction the product of the two filled harmonic-oscillator
Slater determinants is strictly positive on \(\Omega\), after choosing
its overall sign: each determinant is a positive Gaussian times a
Vandermonde polynomial in the ordered coordinates.

In Fock notation this free state fills up-spin levels \(0,\ldots,n-1\)
and down-spin levels \(0,\ldots,m-1\). The spin-raising operator
annihilates it, since every occupied down-spin orbital already has an
up-spin particle. Since its \(S_z\) is \(J\), it has total spin exactly
\(J\).

Its overlap with the interacting positive chamber ground state is
strictly positive. Distinct total-spin eigenspaces are orthogonal. Thus
the interacting ground state in the population sector also has total
spin \(J\), proving

\[
\inf\operatorname{spec}H_{n,m}(g)=E_{n+m,(n-m)/2}(g).
\]

This is an identification of the minimizing sector, not an assertion
that every fixed-population trial state has definite total spin.

\section{C. An elementary three-particle
certificate}\label{appendix-c.-an-elementary-three-particle-certificate}

\subsection{Statement and
normalization}\label{statement-and-normalization}

Let two particles of one spin species have coordinates \(x_1,x_2\), and
let the particle of the other species have coordinate \(y\). For
\(a\geq0\), consider the quadratic form

\[
q_a[\psi]
=\frac12\int_{\mathbb R^3}|\nabla\psi|^2
-a\int_{\mathbb R^3}\bigl[\delta(y-x_1)+\delta(x_2-y)\bigr]|\psi|^2,
\]

on \(H^1(\mathbb R^3)\) functions antisymmetric under
\(x_1\leftrightarrow x_2\). Then

\[
\boxed{q_a[\psi]\geq-\frac{a^2}{4}\|\psi\|_2^2.}
\tag{C.1}\label{eq:C.1}
\]

The constant is sharp. In particular, for normalized states in this
sector,

\[
\boxed{D[\psi]^2\leq T[\psi].}
\tag{C.2}\label{eq:C.2}
\]

This proof treats arbitrary correlated states. It does not invoke the
Bethe ansatz, spectral completeness, or a reduction to product states.

\subsection{A positive threshold
solution}\label{a-positive-threshold-solution}

Assume first that \(a>0\), and put \(\gamma=a/2\). Restrict to the
separately ordered chamber

\[
\Omega=\{(x_1,x_2,y):x_1<x_2\}.
\]

Antisymmetry imposes Dirichlet trace on its boundary. Introduce
translation-invariant variables

\[
r=y-x_1,\qquad s=x_2-y,
\qquad r+s>0.
\]

For any function independent of the center of mass,

\[
-\frac12(\partial_{x_1}^2+\partial_{x_2}^2+\partial_y^2)
=-\partial_r^2-\partial_s^2+\partial_r\partial_s.
\tag{C.3}\label{eq:C.3}
\]

Define the following real function on \(\Omega\):

\[
h(r,s)=
\begin{cases}
e^{\gamma r}-e^{-\gamma s},&r<0,\quad r+s>0,\\[2pt]
e^{-\gamma r}+e^{-\gamma s}-2e^{-\gamma(r+s)},&r>0,\quad s>0,\\[2pt]
e^{\gamma s}-e^{-\gamma r},&s<0,\quad r+s>0.
\end{cases}
\tag{C.4}\label{eq:C.4}
\]

The values on \(r=0\) and \(s=0\) are determined by continuity. The
three open cases exhaust the chamber away from the contact planes.

The function is strictly positive in \(\Omega\). In the first region,

\[
h=e^{\gamma r}\bigl(1-e^{-\gamma(r+s)}\bigr)>0,
\]

and the third region is the reflected version. In the middle region,
with \(p=e^{-\gamma r}\) and \(q=e^{-\gamma s}\),

\[
h=p(1-q)+q(1-p)>0.
\]

It vanishes on the same-species boundary \(r+s=0\), with a linear zero
away from the triple-coincidence set.

Each exponential in \eqref{eq:C.4} has bulk energy \(-\gamma^2\) under \eqref{eq:C.3}.
Hence

\[
-\frac12\Delta h=-\gamma^2 h
\]

away from the contact planes. At \(r=0\), with \(s>0\), both traces
equal \(1-e^{-\gamma s}\), the tangential derivative is continuous, and

\[
\begin{aligned}
\partial_r h(0^+,s)&=-\gamma+2\gamma e^{-\gamma s},\\
\partial_r h(0^-,s)&=\gamma.
\end{aligned}
\]

Therefore

\[
[\partial_r h]_{r=0}
=-2\gamma(1-e^{-\gamma s})=-a h(0,s).
\tag{C.5}\label{eq:C.5}
\]

By reflection, the corresponding statement holds at \(s=0\). In the
coordinates of \eqref{eq:C.3}, the mixed derivative produces no additional delta
distribution: the tangential derivative is continuous across each
contact plane. Equivalently, in the physical coordinates,
\(|\nabla r|^2=|\nabla s|^2=2\), so the singular part of
\(-\tfrac12\Delta h\) at \(r=0\) is
\(-[\partial_rh]\delta(r)=a h\delta(r)\). Consequently

\[
\left[-\frac12\Delta-a\delta(r)-a\delta(s)\right]h
=-\gamma^2h
\quad\text{in distributions on }\Omega.
\tag{C.6}\label{eq:C.6}
\]

The triple-coincidence line is part of the Dirichlet boundary, not an
additional interior interface. There is no separate codimension-two
interaction term in \eqref{eq:C.6}.

\subsection{Ground-state representation and domain
justification}\label{ground-state-representation-and-domain-justification}

Let \(\varphi\in C_c^\infty(\Omega)\), allowed to cross either contact
plane. On its compact support, \(h\) is bounded below by a positive
constant and is locally Lipschitz. Set \(u=\varphi/h\). Expanding the
gradient and using \eqref{eq:C.6} weakly gives

\[
\begin{aligned}
\frac12\int_\Omega|\nabla\varphi|^2
&-a\int_\Omega[\delta(r)+\delta(s)]|\varphi|^2
+\gamma^2\int_\Omega|\varphi|^2\\
&=\frac12\int_\Omega h^2\left|\nabla\left(\frac\varphi h\right)\right|^2
\geq0.
\end{aligned}
\tag{C.7}\label{eq:C.7}
\]

One can verify the identity by splitting into the three regions in
\eqref{eq:C.4}: the interface terms are precisely canceled by \eqref{eq:C.5}. The
weak-form calculation is also valid for complex-valued \(\varphi\), with
real parts in the cross term.

The space \(C_c^\infty(\Omega)\) is dense in \(H_0^1(\Omega)\). The two
contact-trace forms are continuous in the \(H^1\) topology, as follows
by zero extension across the Dirichlet wall and the ordinary hyperplane
trace bound in \(\mathbb R^3\). Thus the inequality in \eqref{eq:C.7} extends to
every \(\varphi\in H_0^1(\Omega)\). No convergence assertion for its
weighted right-hand integral is needed for this extension.

The restriction of an antisymmetric \(H^1(\mathbb R^3)\) function to
\(\Omega\) has zero trace on \(x_1=x_2\), hence lies in
\(H_0^1(\Omega)\). Its squared norm, kinetic energy, and sum of the two
contact expectations on the full space are twice their values on
\(\Omega\). Doubling the chamber inequality establishes \eqref{eq:C.1}. The case
\(a=0\) is immediate from nonnegativity of the kinetic form.

For a normalized state, \eqref{eq:C.1} gives \(T-aD+a^2/4\geq0\) for every
\(a\geq0\). The maximizing choice in \(aD-a^2/4\) is \(a=2D\), which
gives \eqref{eq:C.2}.

\subsection{Sharpness}\label{sharpness}

The two-body relative bound state is

\[
\phi_a(r)=\sqrt{a/2}\,e^{-a|r|/2},
\qquad
\left[-\partial_r^2-a\delta(r)\right]\phi_a
=-\frac{a^2}{4}\phi_a.
\]

Cut it off smoothly at increasing relative distance, put its center of
mass in an increasingly broad smooth wave packet, and put the remaining
majority particle in a remote increasingly broad wave packet. Choose
compact supports so the unpaired particle never meets either member of
the dimer. Antisymmetrize in the two majority coordinates. The two
exchange terms have disjoint supports, so after normalization the
Rayleigh quotient is the sum of the dimer energy and the unpaired
kinetic energy. Relative-cutoff errors tend to zero, and the two
wave-packet kinetic energies tend to zero. Hence

\[
\inf\operatorname{spec}H_{2,1}(-a)\leq-\frac{a^2}{4}.
\]

Together with \eqref{eq:C.1}, this proves equality. This also provides an
elementary independent check of the dimer coefficient in the general
spectral argument.

\section{D. An explicit generic-fiber
check}\label{appendix-d.-an-explicit-generic-fiber-check}

Let \(W=S_N\), with positive roots \(e_i-e_j\), \(i<j\), and positive
chamber \(z_1>\cdots>z_N\). For a regular parameter, the spherical
vector before propagation is

\[
\phi_\lambda(z)=\frac1{N!}\sum_{w\in S_N}c(w\lambda)e^{(w\lambda,z)},
\qquad
c(\mu)=\prod_{i<j}\frac{\mu_i-\mu_j+k}{\mu_i-\mu_j}.
\tag{D.1}\label{eq:D.1}
\]

Assume the distinct cluster momenta \(\nu_j\) are pairwise different.
All entries of \(\lambda\) are then distinct. A coefficient
\(c(w\lambda)\) is nonzero precisely when the entries of each individual
cluster appear in increasing real order among the coordinate positions.
Indeed, if two successive-in-value cluster entries occur in reverse
order, their difference is \(a=-k\), giving a zero factor. Conversely,
preserving every successive-in-value order preserves the entire cluster
order; no remaining within-cluster factor vanishes, and cross-cluster
differences are nonreal.

Call these permutations \emph{allowed shuffles}. Their number is

\[
d=\frac{N!}{q_1!\cdots q_r!}.
\tag{D.2}\label{eq:D.2}
\]

Since the exponential weights in \eqref{eq:D.1} are distinct, polynomial
differential operators separate them by finite interpolation. Hence the
cyclic Hecke module generated by \(\phi_\lambda\) contains every
exponential associated with an allowed shuffle.

For an adjacent transposition \(s_i\), the integral-reflection action on
an exponential is

\[
Q(s_i,k)e^{(\mu,z)}
=\frac{k}{\mu_i-\mu_{i+1}}e^{(\mu,z)}
+\left(1-\frac{k}{\mu_i-\mu_{i+1}}\right)e^{(s_i\mu,z)}.
\tag{D.3}\label{eq:D.3}
\]

If the adjacent entries belong to the same cluster in an allowed
shuffle, they are successive entries and satisfy
\(\mu_i-\mu_{i+1}=-a=k\). The second coefficient is zero, so the
exponential is fixed. If they belong to different clusters, the
difference has nonzero imaginary part, and the second coefficient is
nonzero. Thus the span of the allowed exponentials is stable under the
symmetric-group generators and the polynomial derivatives. It is exactly
\(U(\lambda,k)\).

Choose the allowed exponential in which each cluster occupies a
contiguous block. It is fixed by

\[
W_q=S_{q_1}\times\cdots\times S_{q_r}.
\]

Every allowed shuffle is reached by successive adjacent exchanges of
entries belonging to different clusters. Formula \eqref{eq:D.3} therefore shows
that the \(W\)-orbit of this one exponential spans the whole fiber.
There is a surjective \(W\)-map

\[
\operatorname{Ind}_{W_q}^{S_N}\mathbf1\longrightarrow U(\lambda,k).
\]

Both sides have dimension \eqref{eq:D.2}, so this map is an isomorphism:

\[
\boxed{U(\lambda,k)|_{S_N}\simeq
\operatorname{Ind}_{S_{q_1}\times\cdots\times S_{q_r}}^{S_N}\mathbf1.}
\tag{D.4}\label{eq:D.4}
\]

The propagation map in Section 2 of Heckman--Opdam intertwines
\(Q(w,k)\) with ordinary coordinate permutation. Consequently \eqref{eq:D.4} is
the ordinary coordinate-permutation representation on the propagated
module. Its occurrence in the physical spectral embedding is justified
by Theorem P and Appendix F.

\section{E. Equivalence of the endpoint family and the sharp
contact
bound}\label{appendix-e.-equivalence-of-the-endpoint-family-and-the-sharp-contact-bound}

Assume the scaling-limit theorem has been established: for every
\(b \in [0,1/2]\), every admissible sequence with \(J_N/N \to  b\), and
every fixed real \(t\),

\[
N^{-2}E_{N,J_N}(t\sqrt N)\longrightarrow f_b(t).
\]

Also use the independently established equality between the
fixed-population ground energy and the ground energy of total spin
\(J=(n-m)/2\).

Then the following two statements are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For every \(b \in [0,1/2]\), \[
  \lim_{a\to\infty}\frac{f_b(-a)}{a^2}
  =-\frac14\left(\frac12-b\right).
  \tag{E1}\label{eq:E1}
  \]
\item
  For every finite \(n\ge m\ge 0\) and every normalized full-line wave
  function antisymmetric separately in the two species, \[
  D[\Psi]^2\leq m T[\Psi].
  \tag{E2}\label{eq:E2}
  \]
\end{enumerate}

It is enough in statement 1 to assume the endpoint for all rational
values of \(b\) that arise from finite populations.

\subsubsection{Sharp trace inequality implies the endpoint
family}\label{sharp-trace-inequality-implies-the-endpoint-family}

From \eqref{eq:E2}, completing the square gives, for every \(a\ge 0\),

\[
T-aD\geq-\frac{a^2m}{4}.
\]

The harmonic potential is nonnegative, so after taking \(a\sqrt N\) as
the physical coupling magnitude,

\[
\frac{E_{N,J}(-a\sqrt N)}{N^2}
\geq-\frac{a^2}{4}\frac{m}{N}.
\]

Take the particle-number limit. The uniform dimer construction \eqref{eq:A} gives
the matching upper bound with an additive constant independent of \(a\).
Divide by \(a^2\) and send \(a\) to infinity. This proves \eqref{eq:E1},
including \(b=1/2\), where both sides of the normalized endpoint are
zero.

\subsubsection{Endpoint family implies the sharp finite-system
bound}\label{endpoint-family-implies-the-sharp-finite-system-bound}

Suppose the full-line sharp coupling-one bound fails for some finite
populations \(n\ge m\ge 1\). Put \(q=n+m\). There is a normalized state
with

\[
e:=T[\Psi]-D[\Psi]<-m/4.
\tag{E3}\label{eq:E3}
\]

The strict inequality persists after compact approximation preserving
separate antisymmetry. Such approximation is legitimate because the
contact traces are continuous in the \(H^1\) form norm. Thus assume
\(\Psi\) is supported in \([-R,R]^q\) for some finite \(R\).

Fix \(a>2R\). For each positive integer \(K\), put \(N=Kq\) and
introduce the microscopic coordinate

\[
z=\sqrt N\,x.
\]

The physical harmonic Hamiltonian with coupling \(-a\sqrt N\) is
unitarily equivalent to \(N\) times

\[
\mathcal K_{N,a}
=-\frac12\sum_{i=1}^N\partial_{z_i}^2
-a\sum_{i<j}\delta(z_i-z_j)
+\frac1{2N^2}\sum_{i=1}^Nz_i^2.
\tag{E4}\label{eq:E4}
\]

Scale the compact counterexample by \(a\):

\[
\Psi_a(z_1,\ldots,z_q)=a^{q/2}\Psi(az_1,\ldots,az_q).
\]

It is supported in \([-R/a,R/a]^q\), and its homogeneous expectation at
coupling \(-a\) is exactly \(a^2e\), since kinetic energy scales by
\(a^2\) and contact expectation scales by \(a\).

Take \(K\) translates of this state centered at

\[
c_j=j-(K+1)/2,\qquad j=1,\ldots,K.
\]

Their one-particle supports lie in disjoint unit cells because
\(R/a<1/2\). Form the normalized fermionic product, antisymmetrizing
separately in all majority and all minority coordinates. Disjoint
supports make the homogeneous energy additive and eliminate intercell
contact terms. The trial state has populations \((Kn,Km)\) and
homogeneous energy \(K a^2e\).

This trial need not itself have a definite total spin. That causes no
difficulty: the minimum in its population sector equals the requested
total-spin ground energy at

\[
J_N=K(n-m)/2,
\qquad b=\frac{n-m}{2q}.
\]

Every coordinate in the trial satisfies

\[
|z_i|\leq (K-1)/2+R/a\leq K/2.
\]

Therefore the expectation of the last term in \eqref{eq:E4} is at most

\[
\frac{N(K/2)^2}{2N^2}=\frac{K^2}{8N}.
\]

After recalling that physical energy divided by \(N^2\) equals the
energy of \(\mathcal K_{N,a}\) divided by \(N\), the variational
principle gives the exact uniform estimate

\[
\frac{E_{N,J_N}(-a\sqrt N)}{N^2}
\leq\frac{a^2e}{q}+\frac1{8q^2}.
\tag{E5}\label{eq:E5}
\]

First send \(K\) to infinity at the fixed value of \(a\). The
established scaling-limit theorem yields

\[
f_b(-a)\leq\frac{a^2e}{q}+\frac1{8q^2}.
\]

Now send \(a\) to infinity. This implies

\[
\limsup_{a\to\infty}\frac{f_b(-a)}{a^2}\leq\frac eq
<-\frac{m}{4q}.
\]

But \(1/2-b=m/q\), so this contradicts \eqref{eq:E1}. Hence the coupling-one
sharp inequality \(T-D\ge -m/4\) holds for every finite pair of
populations.

Finally, the coupling-one statement is equivalent to the trace
inequality \eqref{eq:E2}. If a normalized state violated \eqref{eq:E2}, then \(T>0\) and
its dilation by

\[
s=\frac{D}{2T}
\]

would have coupling-one energy

\[
s^2T-sD=-\frac{D^2}{4T}<-\frac m4,
\]

which is impossible. The case \(m=0\) is trivial because \(D=0\).

This equivalence is established independently of the spectral
construction. The sharp finite-system inequality is proved by Theorem P
and the finite-group projection; the uniform endpoint follows from its
combination with the disjoint-dimer upper bound. Thus both equivalent
assertions are established without an additional physical spectral
hypothesis.

\section{F. Physical spectral support for the attractive type-A
contact
Hamiltonian}\label{appendix-f.-physical-spectral-support-for-the-attractive-type-a-contact-hamiltonian}

The spectral input from \cite{HeckmanOpdam} used in this appendix is the invariant
positive isometry of Theorem 1.5 and Remark 3.21, with the type-A
residual-space classification in Proposition 4.1. We also use the
algebraic integral-reflection representation, propagation map, and
uniqueness of the spherical generalized eigenfunction in \cite[Theorem 1.2 and Section 2]{HeckmanOpdam}. The passage from these invariant and algebraic
statements to the full physical Hilbert space is proved below.
Surjectivity of the invariant isometry and completeness of a
nonsymmetric Bethe ansatz are not assumed.

\subsection{F.1. Notation and spectral
theorem}\label{f.1.-notation-and-spectral-theorem}

Fix \(N\ge1\). Let \(e_1,\ldots,e_N\) be the standard basis, and set

\[
\mathcal H=L^2(\mathbb R^N),\qquad
W=S_N,\qquad
R_+=\{e_i-e_j:1\le i<j\le N\},
\]

and let the positive chamber be

\[
C_+=\{x_1>x_2>\cdots>x_N\}.
\]

For \(\alpha\in R_+\), write \(r_\alpha\) for reflection in
\(\alpha^\perp\), and set \(s_i=r_{e_i-e_{i+1}}\). We use \(\alpha>0\)
as shorthand for \(\alpha\in R_+\). Coordinate permutations act by

\[
(w u)(x)=u(w^{-1}x).
\]

For real \(k\), let \(\mathscr H_k\) be the selfadjoint operator
associated with the closed form

\[
q_k[u]=\sum_{i=1}^N\|\partial_i u\|_2^2
       +2k\sum_{i<j}\int\delta(x_i-x_j)|u(x)|^2\,dx,
\qquad D(q_k)=H^1(\mathbb R^N).
\tag{F.1}\label{eq:F.1}
\]

The delta terms are trace forms, with the normalization

\[
\int\delta(\alpha\cdot x)|u(x)|^2\,dx
=|\alpha|^{-1}\int_{\alpha^\perp}|\operatorname{Tr}u|^2\,d\sigma.
\]

Here \(d\sigma\) is Euclidean surface measure. The standard
finite-family trace estimate makes this form closed and semibounded. In
particular, for a suitable finite \(c\),

\[
q_k[u]+c\|u\|_2^2\asymp\|u\|_{H^1}^2.
\tag{F.2}\label{eq:F.2}
\]

Constants in the analytic construction may depend on the fixed \(N\) and
\(k\).

Let \(\mathcal P=\mathbb C[\zeta_1,\ldots,\zeta_N]\), and write
\(p(\partial)=p(\partial_1,\ldots,\partial_N)\). The type-A graded Hecke
algebra \(\mathbb H_k\) is generated by \(\mathcal P\) and \(W\), with
the cross relations represented in \eqref{eq:F.13} below; its center is
\(\mathcal P^W\) \cite[Section 2]{HeckmanOpdam}. Its integral-reflection realization
has polynomial generators acting by derivatives and simple reflections
acting by

\[
(Q(s_i,k)f)(x)
=f(s_i x)+k\int_0^{x_i-x_{i+1}}
f\bigl(x-t(e_i-e_{i+1})\bigr)\,dt.
\tag{F.3}\label{eq:F.3}
\]

These operators extend to the representation \(Q(w,k)\) of \(W\)
described in \cite[Section 2]{HeckmanOpdam}.

For \(\lambda\in\mathbb C^N\), set

\[
E(\lambda)=
\{f\in C^\infty(\mathbb R^N):
p(\partial)f=p(\lambda)f\text{ for every }p\in\mathcal P^W\}.
\tag{F.4}\label{eq:F.4}
\]

This is the finite-dimensional exponential-polynomial eigenspace of
\cite[Section 2]{HeckmanOpdam}. Let \(U(\lambda,k)\) be the submodule generated by
its \(Q(W)\)-invariant vector normalized to have value one at the
origin. Its irreducibility and uniqueness as a submodule are recalled
with proof in Section F.9.

\textbf{Theorem F.1 (Physical spectral support).} Let \(k=-a<0\). For
each partition \(q=(q_1,\ldots,q_r)\) of \(N\) and
\(\nu\in\mathbb R^r\), arrange the parameter \(\lambda(q,\nu)\) in
consecutive blocks as

\[
\lambda_{j,s}=i\nu_j+a\left(s-\frac{q_j+1}{2}\right),
\qquad
s=1,\ldots,q_j,
\qquad
\sum_j q_j=N.
\tag{F.5}\label{eq:F.5}
\]

There exist nonnegative Borel measures \(\mu_q\), measurable Hilbert
multiplicity spaces \(\mathcal M_{q,\nu}\), and a \(W\)-equivariant
isometry

\[
\mathcal U:\mathcal H\longrightarrow
\bigoplus_q\int_{\mathbb R^r}^{\oplus}
\bigl(U(\lambda(q,\nu),k)\otimes\mathcal M_{q,\nu}\bigr)
\,d\mu_q(\nu).
\tag{F.6}\label{eq:F.6}
\]

The action on \(\mathcal H\) is ordinary coordinate permutation, and the
action on each multiplicity space is trivial. The occurring
\(U\)-modules carry positive inner products inherited from the physical
representation. The energy multiplier is

\[
\varepsilon(q,\nu)
=-\sum_i\lambda_i^2
=\sum_j q_j\nu_j^2
-\frac{a^2}{12}\sum_jq_j(q_j^2-1).
\tag{F.7}\label{eq:F.7}
\]

For every Borel set \(I\subset\mathbb R\),

\[
\mathcal U\mathbf1_I(\mathscr H_k)
=M_{\mathbf1_{\{\varepsilon(q,\nu)\in I\}}}\mathcal U,
\tag{F.8}\label{eq:F.8}
\]

where \(M_f\) denotes multiplication by \(f\) on the direct integral.
The theorem specifies the support and representation types needed for
form inequalities; no exact multiplicity formula is required.

\textbf{Proof.} Sections F.2--F.6 construct the physical Hecke
representation and prove its spherical cyclicity for real \(k\).
Sections F.7--F.9 use the attractive invariant isometry to identify its
spectral support and irreducible factors.

\subsection{F.2. The physical first-order
operators}\label{f.2.-the-physical-first-order-operators}

For \(\xi\in\mathbb R^N\), write

\[
\chi_\alpha(x)=\mathbf 1_{\{\alpha\cdot x<0\}},
\qquad
B_\xi=k\sum_{\alpha\in R_+}(\xi,\alpha)\chi_\alpha r_\alpha,
\qquad
D_\xi=\partial_\xi+B_\xi.
\tag{F.9}\label{eq:F.9}
\]

All roots have squared length two. Every \(B_\xi\) is bounded on
\(\mathcal H\). Define \(D_\xi\) on the full directional Sobolev domain
of \(\partial_\xi\). It is closed and generates a strongly continuous
group by the bounded-perturbation theorem. For the coordinate
directions, abbreviate \(D_i=D_{e_i}\) and \(B_i=B_{e_i}\). Their common
first domain is exactly

\[
\bigcap_iD(D_i)=H^1(\mathbb R^N).
\tag{F.10}\label{eq:F.10}
\]

The graph norm on this intersection is equivalent to the usual \(H^1\)
norm.

The conjugation identity preceding \cite[Theorem 2.4]{HeckmanOpdam}, substituted
into the propagation formula \cite[equation (2.6)]{HeckmanOpdam}, gives \eqref{eq:F.9}. Thus
these operators act on propagated generalized eigenfunctions as the
polynomial generators. We establish their Hilbert-space properties
directly.

Since

\[
(\chi_\alpha r_\alpha)^*
=r_\alpha\chi_\alpha
=(1-\chi_\alpha)r_\alpha,
\]

one has, with equality of domains,

\[
D_\xi^*=-D_\xi+C_\xi,
\qquad
C_\xi=k\sum_{\alpha>0}(\xi,\alpha)r_\alpha.
\tag{F.11}\label{eq:F.11}
\]

Equivalently, if \(w_0\) reverses the coordinates,

\[
D_\xi^*=-w_0D_{w_0\xi}w_0.
\tag{F.12}\label{eq:F.12}
\]

This follows directly by conjugating the step coefficients, because
\(w_0\) takes every positive root to a negative root.

The simple-reflection cross relations hold on \(H^1\):

\[
s_iD_\xi-D_{s_i\xi}s_i=k(\xi,e_i-e_{i+1})I.
\tag{F.13}\label{eq:F.13}
\]

To check \eqref{eq:F.13}, the ordinary derivative terms cancel. The simple
reflection permutes the positive roots other than its own root; those
terms also cancel. For the remaining root, the two indicators add to
one. Thus the ordinary permutations and the \(D_i\) realize the graded
Hecke relations once the commutation of the \(D_i\) has been
established.

\subsection{F.3. Commuting closed
generators}\label{f.3.-commuting-closed-generators}

\subsubsection{F.3.1. The bounded step
terms}\label{f.3.1.-the-bounded-step-terms}

The relevant bounded identities are

\[
[B_i,B_j]=0,
\qquad
\sum_iB_i^2=0.
\tag{F.14}\label{eq:F.14}
\]

Here is an elementary type-A verification. Disjoint transpositions
commute and preserve each other's step coefficients. A single root
contributes zero to a square because

\[
(\chi_\alpha r_\alpha)^2
=\chi_\alpha(1-\chi_\alpha)I=0.
\]

It remains to check each triple \(i<j<l\). Put

\[
\alpha=e_i-e_j,\quad\beta=e_j-e_l,\quad\gamma=e_i-e_l,
\quad
A=\chi_\alpha r_\alpha,\quad
B=\chi_\beta r_\beta,\quad
C=\chi_\gamma r_\gamma.
\]

The contributions to \(B_i,B_j,B_l\) are \(k(A+C),k(-A+B),k(-B-C)\). The
only scalar identity needed is

\[
\chi_\gamma(\chi_\alpha+\chi_\beta-1)
=\chi_\alpha\chi_\beta.
\tag{F.15}\label{eq:F.15}
\]

If both right-side indicators are one, transitivity of the ordering
gives \(\chi_\gamma=1\); if both are zero it gives \(\chi_\gamma=0\); if
they differ, both sides of \eqref{eq:F.15} vanish. This proves \eqref{eq:F.15} away from
the null set of collision hyperplanes.

The coefficient of one three-cycle in

\[
[A,B]+[A,C]+[C,B]
\]

is the left side of \eqref{eq:F.15} minus its right side; the other coefficient
is its negative. This proves the first identity in \eqref{eq:F.14}. The cross
terms in

\[
(A+C)^2+(-A+B)^2+(-B-C)^2
\]

give the same identity, proving the second. This proves \eqref{eq:F.14} as
bounded-operator identities on \(L^2\).

\subsubsection{F.3.2. Smooth
approximation}\label{f.3.2.-smooth-approximation}

Choose smooth functions \(0\le\chi^\epsilon\le1\) converging pointwise
almost everywhere to \(\mathbf1_{(-\infty,0)}\), with each derivative
bounded for fixed \(\epsilon>0\), and put

\[
B_i^\epsilon
=k\sum_{\alpha>0}\alpha_i\chi^\epsilon(\alpha\cdot x)r_\alpha,
\qquad
D_i^\epsilon=\partial_i+B_i^\epsilon.
\tag{F.16}\label{eq:F.16}
\]

Then \(B_i^\epsilon\to B_i\) strongly on \(L^2\), and their operator
norms are bounded uniformly in \(\epsilon\).

On \(H^2\), the potentially unbounded terms in the commutator cancel
exactly:

\[
[D_i^\epsilon,D_j^\epsilon]
=[B_i^\epsilon,B_j^\epsilon].
\tag{F.17}\label{eq:F.17}
\]

For completeness, differentiating a single reflected term gives

\[
\partial_i(\chi(\alpha\cdot x)r_\alpha u)
=\alpha_i\chi'(\alpha\cdot x)r_\alpha u
 +\chi(\alpha\cdot x)r_\alpha\partial_{r_\alpha e_i}u.
\]

In the difference with \(i,j\) exchanged, the coefficient of \(\chi'\)
is \(\alpha_i\alpha_j-\alpha_j\alpha_i=0\). The remaining reflected
derivative coefficient is zero because

\[
r_\alpha e_i-e_i=-\alpha_i\alpha,
\qquad
\alpha_j(r_\alpha e_i-e_i)
-\alpha_i(r_\alpha e_j-e_j)=0.
\]

Consequently the commutators in \eqref{eq:F.17} are uniformly bounded on \(L^2\)
and converge strongly to zero by \eqref{eq:F.14}. The strong convergence suffices
for the argument below.

\subsubsection{F.3.3. The limiting
groups}\label{f.3.3.-the-limiting-groups}

Let \(T_i^\epsilon(t)=e^{tD_i^\epsilon}\) and \(T_i(t)=e^{tD_i}\).
Bounded perturbation gives, uniformly in \(\epsilon\),

\[
\|T_i^\epsilon(t)\|,\ \|T_i(t)\|\le e^{b|t|}
\tag{F.18}\label{eq:F.18}
\]

for a finite \(b\). The usual variation-of-constants identity, strong
convergence of the bounded perturbations, and uniform boundedness imply

\[
T_i^\epsilon(t)u\longrightarrow T_i(t)u
\]

uniformly on compact \(t\)-intervals, for every \(u\in L^2\). One can
see the uniformity directly by observing that a strongly convergent
uniformly bounded family converges uniformly on each compact subset of
\(L^2\), and that \(\{T_i(s)u:|s|\le T\}\) is compact.

For fixed \(\epsilon\), smooth bounded coefficients imply that
\(T_i^\epsilon(t)\) preserves every integer Sobolev space.
Differentiating on \(H^2\), and then extending to \(H^1\), gives

\[
D_j^\epsilon T_i^\epsilon(t)u
=T_i^\epsilon(t)D_j^\epsilon u
 +\int_0^t T_i^\epsilon(t-s)
    [D_j^\epsilon,D_i^\epsilon]
    T_i^\epsilon(s)u\,ds.
\tag{F.19}\label{eq:F.19}
\]

The integral tends to zero strongly. Indeed its middle factor is
uniformly bounded and strongly tends to zero; the groups have the
uniform bound \eqref{eq:F.18} and converge uniformly on compact time intervals.
Dominated convergence, or uniform convergence on the compact limiting
group orbit, applies. No uniform Sobolev bound on the smooth coefficient
approximations is being assumed.

For \(u\in H^1\), the right side of \eqref{eq:F.19} therefore converges to
\(T_i(t)D_j u\). At the same time,

\[
\partial_jT_i^\epsilon(t)u
=D_j^\epsilon T_i^\epsilon(t)u
 -B_j^\epsilon T_i^\epsilon(t)u
\]

converges in \(L^2\). Closedness of the ordinary derivative proves

\[
T_i(t)u\in H^1,
\qquad
D_jT_i(t)u=T_i(t)D_j u.
\tag{F.20}\label{eq:F.20}
\]

Since \(H^1\) is a graph core for each directional operator \(D_j\),
\eqref{eq:F.20} extends to its entire domain. A bounded operator preserving a
generator's domain and commuting with that generator commutes with its
strongly continuous group. Hence

\[
T_i(t)T_j(s)=T_j(s)T_i(t)
\qquad(s,t\in\mathbb R).
\tag{F.21}\label{eq:F.21}
\]

Hence the closed generators have pairwise commuting strongly continuous
groups.

\subsection{F.4. Identification of the physical
Hamiltonian}\label{f.4.-identification-of-the-physical-hamiltonian}

Define the joint strongly continuous group representation

\[
G(t)=T_1(t_1)\cdots T_N(t_N),
\qquad
\|G(t)\|\le e^{b\sum_i|t_i|}.
\tag{F.22}\label{eq:F.22}
\]

Let \(\mathcal D_\infty\) be the common smooth domain, consisting of
vectors on which every finite product of the \(D_i\) is defined. For a
multiindex \(\alpha\in\mathbb N_0^N\), write
\(D^\alpha=D_1^{\alpha_1}\cdots D_N^{\alpha_N}\). The domain
\(\mathcal D_\infty\) is dense: for \(\rho\in C_c^\infty(\mathbb R^N)\),
the Bochner convolution

\[
G(\rho)u=\int\rho(t)G(t)u\,dt
\tag{F.23}\label{eq:F.23}
\]

is a common smooth vector, with

\[
D^\alpha G(\rho)u
=(-1)^{|\alpha|}\int(\partial^\alpha\rho)(t)G(t)u\,dt.
\tag{F.24}\label{eq:F.24}
\]

For \(s>0\), let

\[
S_su=(4\pi s)^{-N/2}
\int_{\mathbb R^N}e^{-|t|^2/(4s)}G(t)u\,dt.
\tag{F.25}\label{eq:F.25}
\]

The exponential bound on \(G\) permits every derivative and convolution
operation here. The Gaussian convolution identity proves
\(S_sS_r=S_{s+r}\), and the approximate-identity argument proves
\(S_su\to u\) in \(L^2\) as \(s\downarrow0\). Gaussian differentiation
and \eqref{eq:F.24} give

\[
S_su\in\bigcap_\alpha D(D^\alpha),
\qquad
\frac{d}{ds}S_su=\sum_iD_i^2S_su.
\tag{F.26}\label{eq:F.26}
\]

Its identification with the physical semigroup follows from the
quadratic form.

For every \(u\in H^1\), the following identity holds distributionally,
with the left side interpreted as
\(\sum_i[\partial_i(D_i u)+B_iD_i u]\):

\[
\sum_iD_i^2u
=\Delta u-2k\sum_{\alpha>0}\delta(\alpha\cdot x)u.
\tag{F.27}\label{eq:F.27}
\]

To verify it, the first derivative terms cancel since
\(r_\alpha\alpha=-\alpha\). The distributional derivative of the step
function contributes

\[
k\sum_i\alpha_i\partial_i\chi_\alpha
=-k|\alpha|^2\delta(\alpha\cdot x)
=-2k\delta(\alpha\cdot x).
\]

The reflection acts trivially on the trace at its own hyperplane. The
remaining quadratic bounded term is zero by \(\sum_iB_i^2=0\). The
Sobolev product and trace identities used here hold for \(H^1\)
functions by approximation.

Now put \(v=S_su\). Then \(v\in H^1\) and \(\sum_iD_i^2v\in L^2\).
Equation \eqref{eq:F.27}, tested first on compact smooth functions and then
extended by \(H^1\) density, gives

\[
q_k[v,h]
=\left\langle-\sum_iD_i^2v,h\right\rangle
\qquad(h\in H^1).
\tag{F.28}\label{eq:F.28}
\]

The representation theorem for the closed form therefore gives

\[
S_su\in D(\mathscr H_k),
\qquad
\mathscr H_kS_su=-\frac{d}{ds}S_su.
\tag{F.29}\label{eq:F.29}
\]

Uniqueness of the strong solution of the semibounded selfadjoint heat
equation, with \(S_su\to u\), yields

\[
S_s=e^{-s\mathscr H_k}.
\tag{F.30}\label{eq:F.30}
\]

Thus the semigroup constructed from the joint group is the semigroup of
the specified contact-form operator.

Since \(G(t)\) commutes with the Gaussian averages, it commutes with
\(e^{-s\mathscr H_k}\), and hence with every spectral projection of
\(\mathscr H_k\). Therefore every \(D_i\) commutes with those
projections on its domain.

\subsection{F.5. Analytic chamber germs on energy
bands}\label{f.5.-analytic-chamber-germs-on-energy-bands}

Choose \(c_0\ge0\) with \(\mathscr H_k\ge-c_0\), and let

\[
P_E=\mathbf1_{[-c_0,E]}(\mathscr H_k),
\qquad
\mathcal H_E=P_E\mathcal H.
\tag{F.31}\label{eq:F.31}
\]

The form estimate \eqref{eq:F.2} implies \(\mathcal H_E\subset H^1\) and

\[
\|D_i u\|_2\le M_E\|u\|_2
\qquad(u\in\mathcal H_E).
\tag{F.32}\label{eq:F.32}
\]

The \(D_i\) preserve \(\mathcal H_E\), so each is bounded there.
Ordinary permutations preserve the band because they preserve the form.
Equations \eqref{eq:F.11}--\eqref{eq:F.13} and \eqref{eq:F.21} give a bounded star-representation
of the graded Hecke algebra on every \(\mathcal H_E\).

On \(C_+\), every step coefficient is zero. Consequently, for a
multiindex \(\alpha\) and \(u\in\mathcal H_E\),

\[
\partial^\alpha(u|_{C_+})=(D^\alpha u)|_{C_+},
\qquad
\|\partial^\alpha u\|_{L^2(C_+)}
\le M_E^{|\alpha|}\|u\|_2.
\tag{F.33}\label{eq:F.33}
\]

Repeated differentiation is legitimate because every \(D\)-monomial
remains in the same band and therefore in \(H^1\).

The same conclusion on every other chamber follows by applying \eqref{eq:F.33} to
\(wu\). Fix an integer \(r>N/2\), and apply a Sobolev extension and
embedding theorem on the fixed bounded Lipschitz domain
\(C_+\cap B(0,2)\). Applying it to each \(\partial^\alpha u\), with the
same extension and embedding order \(r\), gives

\[
\sup_{\overline{C_+}\cap B(0,1)}|\partial^\alpha u|
\le C_E\max(1,M_E)^{|\alpha|}\|u\|_2.
\tag{F.34}\label{eq:F.34}
\]

Constants in \eqref{eq:F.34} are independent of \(\alpha\). The same reasoning
applies on every fixed bounded portion of a chamber. Taylor's theorem
now shows that \(u|_{C_+}\) has an analytic germ at the chamber vertex
and is real analytic on the chamber. These local germs and analytic
continuation in the connected chamber will be used below.

Every band vector has a continuous representative up to each chamber
face. Its global \(H^1\) membership forces its two traces to agree
almost everywhere on an adjacent face. Those traces are continuous, so
they agree everywhere on that face and, by continuity, also at the
vertex. Thus all chambers give the same value \(u(0)\). This reasoning
also applies to every \(D^\alpha wu\), since it remains in the band.

In particular, if

\[
e=|W|^{-1}\sum_{w\in W}w,
\]

then

\[
(ev)(0)=v(0)
\qquad(v\in\mathcal H_E).
\tag{F.35}\label{eq:F.35}
\]

\subsection{F.6. Spherical cyclicity}\label{f.6.-spherical-cyclicity}

Let \(\mathcal M_E\) be the closed subspace of \(\mathcal H_E\)
generated by applying the Hecke algebra to \(e\mathcal H_E\). Since this
is a bounded star-representation, \(\mathcal M_E\) and its orthogonal
complement \(\mathcal K_E\) reduce every Hecke operator. Also
\(e\mathcal K_E=0\).

Take \(u\in\mathcal K_E\). For every polynomial \(p\) and every
\(w\in W\),

\[
e\,p(D)wu=0.
\tag{F.36}\label{eq:F.36}
\]

Evaluate at the common chamber vertex and use \eqref{eq:F.35}:

\[
(p(D)wu)(0)=0.
\tag{F.37}\label{eq:F.37}
\]

On \(C_+\), these values equal \((p(\partial)(wu))(0)\). Taking \(p\) to
be each monomial shows that every chamber Taylor coefficient vanishes.
The analytic germ of \(wu\) therefore vanishes near the vertex; analytic
continuation makes it vanish on all of \(C_+\). As \(w\) runs over
\(W\), this proves \(u=0\) on every chamber. Thus

\[
\mathcal H_E
=\overline{\operatorname{span}\{h v:h\in\mathbb H_k,\ v\in e\mathcal H_E\}}.
\tag{F.38}\label{eq:F.38}
\]

Thus the invariant subspace is cyclic for the physical Hecke
representation on each energy band.

\subsection{F.7. Common cores and the invariant spectral
intertwiner}\label{f.7.-common-cores-and-the-invariant-spectral-intertwiner}

We next construct common graph cores and prove spectral intertwining for
the closed central operators.

\subsubsection{F.7.1. Compactly supported common smooth
vectors}\label{f.7.1.-compactly-supported-common-smooth-vectors}

The group \(T_i(t)\) has finite propagation in Euclidean radius:

\[
\operatorname{supp}(u)\subset B(0,R)
\quad\Longrightarrow\quad
\operatorname{supp}(T_i(t)u)\subset B(0,R+|t|).
\tag{F.39}\label{eq:F.39}
\]

Indeed the Dyson expansion relative to ordinary translations consists of
translations whose total elapsed length is \(|t|\), interspersed with
bounded reflection terms. Reflections preserve Euclidean radius. Each
term has the stated support, and the Dyson series converges in \(L^2\).
Negative times follow by applying the same argument to \(-D_i\).

Thus \(G(\rho)u\) in \eqref{eq:F.23} has compact support whenever both \(\rho\)
and \(u\) do. By \eqref{eq:F.24} it is a common smooth vector. Denote the linear
space of all such vectors by \(\mathcal C\). The Hecke relations show
that \(W\) preserves the common smooth domain; it also preserves compact
support. If necessary, replace \(\mathcal C\) by its finite \(W\)-span.
Its spherical average is therefore a compact common smooth subspace.

\subsubsection{F.7.2. Global selfadjoint central
operators}\label{f.7.2.-global-selfadjoint-central-operators}

Let \(p\) be a real homogeneous \(W\)-invariant polynomial of degree
\(d\). On every energy band, \(p(D)\) is bounded and

\[
p(D)^*=(-1)^d p(D).
\tag{F.40}\label{eq:F.40}
\]

Equation \eqref{eq:F.40} follows from \eqref{eq:F.12}, the commutativity of the \(D_i\),
and \(W\)-invariance of \(p\). To construct the global operators
explicitly, partition the energy axis into bounded strips:

\[
I_\ell=[-c_0+\ell,-c_0+\ell+1),\qquad
Q_\ell=\mathbf1_{I_\ell}(\mathscr H_k),\qquad
\mathcal K_\ell=Q_\ell\mathcal H,\qquad \ell\in\mathbb N_0.
\tag{F.41}\label{eq:F.41}
\]

Then \(\mathcal H=\bigoplus_{\ell\ge0}\mathcal K_\ell\), and each strip
reduces the Hecke action. On \(\mathcal K_\ell\), the operator
\(A_{p,\ell}=i^dp(D)|_{\mathcal K_\ell}\) is bounded and selfadjoint by
\eqref{eq:F.40}. Define

\[
\begin{aligned}
A_p&=\bigoplus_{\ell\ge0}A_{p,\ell},\\
D(A_p)&=\left\{u\in\mathcal H:
\sum_{\ell\ge0}\|A_{p,\ell}Q_\ell u\|_2^2<\infty\right\},\\
A_pu&=\sum_{\ell\ge0}A_{p,\ell}Q_\ell u.
\end{aligned}
\tag{F.42}\label{eq:F.42}
\]

This orthogonal sum is selfadjoint. The bounded central operators
commute on every common strip, so the global \(A_p\) strongly commute
with each other and with \(\mathscr H_k\). Each \(G(t)\) also commutes
with \(A_p\) on its domain, because it reduces every strip and commutes
there with the polynomial action.

For \(v\in\mathcal D_\infty\), this realization agrees with the
polynomial differential-reflection action. Indeed the energy projections
commute with every closed generator and hence with its products on their
domains, so

\[
A_pP_Ev=i^dp(D)P_Ev=i^dP_Ep(D)v.
\tag{F.43}\label{eq:F.43}
\]

The right side converges in \(L^2\) as \(E\to\infty\), while
\(P_Ev\to v\). Closedness gives \(v\in D(A_p)\) and \(A_pv=i^dp(D)v\).
Therefore polynomial differentiation of a group-convolution kernel
computes the closed operator \(A_pG(\rho)\).

The space \(\mathcal C\) is a graph core for each \(A_p\). For
\(u\in D(A_p)\), approximate the identity by compactly supported
group-convolution kernels \(\rho_\epsilon\). The bounded operators
\(G(\rho_\epsilon)\) commute with \(A_p\), and

\[
G(\rho_\epsilon)u\to u,
\qquad
A_pG(\rho_\epsilon)u
=G(\rho_\epsilon)A_pu\to A_pu.
\tag{F.44}\label{eq:F.44}
\]

For fixed \(\epsilon\), both \(G(\rho_\epsilon)\) and
\(A_pG(\rho_\epsilon)\) are bounded on \(L^2\); the latter follows by
moving the polynomial derivatives to the convolution kernel as in
\eqref{eq:F.24}. Approximate \(u\) in \(L^2\) by compactly supported inputs and
then apply \(G(\rho_\epsilon)\). This gives graph approximation by
compact common smooth vectors. Averaging by \(e\) proves the same core
assertion for the spherical restriction of \(A_p\).

\subsubsection{F.7.3. Intertwining the invariant
isometry}\label{f.7.3.-intertwining-the-invariant-isometry}

Put \(u_0=N^{-1/2}(1,\ldots,1)\) and \(X_0=u_0^\perp\). The root system
is essential on \(X_0\); the remaining coordinate \(y=(x,u_0)\) is free:

\[
\mathbb R^N=X_0\oplus\mathbb R u_0,\qquad
\mathscr H_k=\mathscr H_{k,0}\otimes I+I\otimes(-\partial_y^2).
\tag{F.45}\label{eq:F.45}
\]

Here \(\mathscr H_{k,0}\) is the relative contact-form operator on
\(L^2(X_0)\), and the tensor identity uses
\(L^2(\mathbb R^N)=L^2(X_0)\otimes L^2(\mathbb R_y)\). Apply \cite[Theorem 1.5 and Remark 3.21]{HeckmanOpdam} on \(X_0\), and tensor its invariant
isometry with the ordinary Fourier isometry in the free center-of-mass
coordinate. With the kernel \(e^{-i\eta y}\), the latter uses measure
\(d\eta/(2\pi)\). If \(\phi_0\) is the relative invariant generalized
eigenfunction normalized at the origin, its full-space counterpart is

\[
\phi(\lambda_0+i\eta u_0,k;x_0+yu_0)
=e^{i\eta y}\phi_0(\lambda_0,k;x_0),
\qquad \lambda_0\in(X_0)_{\mathbb C}.
\]

Thus the essential-root-space result in \cite{HeckmanOpdam} gives the following
invariant isometry on the full physical space. For \(N=1\), this is
simply the ordinary Fourier isometry.

Denote this invariant isometry by

\[
\mathcal F_0:\mathcal H^W
\longrightarrow L^2(\Lambda,\nu_P)^W,
\tag{F.46}\label{eq:F.46}
\]

where \(\Lambda\) is the finite union of the type-A residual parameter
spaces in \eqref{eq:F.5}, and \(\nu_P\) denotes the corresponding positive
residual measure, including the free Fourier factor. The relative
constraint on the sum of the string centers is removed by the free
center-of-mass parameter. The transform has the following kernel on
compactly supported vectors:

\[
(\mathcal F_0u)(\lambda)
=\int u(x)\phi(-\lambda,k;x)\,dx.
\tag{F.47}\label{eq:F.47}
\]

Formula \eqref{eq:F.47} continues to hold for any compactly supported \(L^2\)
spherical vector: approximate it in \(L^2\), with a fixed bounded
support, by the compact smooth functions away from the walls used in the
original transform. The integral converges pointwise because the kernel
is bounded on that fixed compact set; the isometry gives convergence in
spectral \(L^2\), identifying the two almost everywhere.

The propagated spherical generalized eigenfunction and all its
\(D\)-derivatives are globally \(H^1_{\mathrm{loc}}\), and, for every
\(p\in\mathcal P^W\),

\[
p(D)\phi(\lambda,k;\cdot)
=p(\lambda)\phi(\lambda,k;\cdot).
\tag{F.48}\label{eq:F.48}
\]

This is the algebraic propagation identity of \cite[Section 2]{HeckmanOpdam}. To
check the stated local Sobolev property directly, propagation gives
finitely many analytic chamber pieces with matching boundary values;
their first derivatives are locally bounded on each closed chamber
piece, so the resulting continuous function is globally
\(H^1_{\mathrm{loc}}\). Applying a polynomial generator before
propagation proves the same property for every \(D\)-derivative. Now let
\(p\in\mathcal P^W\) be real and homogeneous of degree \(d\). Because
vectors in \(e\mathcal C\) have compact support and all required
first-order domains, repeated integration by parts using \eqref{eq:F.11} is
legitimate against \eqref{eq:F.48}. The formal transpose of \(p(D)\) is
\((-1)^dp(D)\), and all boundary terms cancel. Hence

\[
\mathcal F_0(p(D)u)(\lambda)
=p(\lambda)\mathcal F_0u(\lambda),
\qquad u\in e\mathcal C.
\tag{F.49}\label{eq:F.49}
\]

On the type-A residual support,

\[
-\overline\lambda\in W\lambda.
\tag{F.50}\label{eq:F.50}
\]

Indeed reversal inside each centered string proves \eqref{eq:F.50}. Thus
\(i^dp(\lambda)\) is real. Multiplication by this function is
selfadjoint in the target of \eqref{eq:F.46}.

Use the graph core from Section F.7.2 and closedness to extend \eqref{eq:F.49} to

\[
\mathcal F_0 A_p\subset M_{i^dp(\lambda)}\mathcal F_0.
\tag{F.51}\label{eq:F.51}
\]

For a selfadjoint source operator and a selfadjoint target multiplier,
an isometry satisfying \eqref{eq:F.51} intertwines their resolvents at every
nonreal point. Applying \eqref{eq:F.51} to \((A_p-z)^{-1}u\) gives directly

\[
\mathcal F_0(A_p-z)^{-1}
=(M_{i^dp(\lambda)}-z)^{-1}\mathcal F_0.
\tag{F.52}\label{eq:F.52}
\]

Both signs of the imaginary part are available. Hence the isometry's
range is reducing for each multiplier, and the isometry intertwines the
joint central spectral measures.

\subsection{F.8. The full physical central
support}\label{f.8.-the-full-physical-central-support}

Choose the elementary symmetric polynomials \(p_1,\ldots,p_N\) as
generators of \(\mathcal P^W\), with \(\deg p_j=j\), and use the joint
selfadjoint center coordinates

\[
z_j=i^jp_j(\lambda).
\tag{F.53}\label{eq:F.53}
\]

On an energy band, the operators \(A_{p_j}\) are bounded commuting
selfadjoint operators. Their joint spectral projections commute with
every \(D_i\) and every \(w\in W\).

By \eqref{eq:F.52}, the spherical joint spectral measure is supported on the
image of \(\Lambda\) under \eqref{eq:F.53}. This image is a Borel set: there are
finitely many residual affine subspaces, and the elementary symmetric
invariant map is proper, since bounded polynomial coefficients bound all
polynomial roots. If \(Q\) is any joint spectral projection on the
complementary set, then \(Qe=0\). Since \(Q\) commutes with the whole
Hecke representation, the cyclicity identity \eqref{eq:F.38} implies \(Q=0\). The
full physical joint spectrum is therefore supported on the same residual
central characters.

The same argument applies to every Borel set of zero spherical central
measure. Taking countable dense families of spherical vectors and their
Hecke translates shows that the full physical central measure can be
chosen absolutely continuous with respect to the pushforward of
\(\nu_P\).

\subsection{F.9. Identification of the physical
fibers}\label{f.9.-identification-of-the-physical-fibers}

The joint spectral theorem on each band decomposes the bounded Hecke
representation over its central characters. Each fiber factors through
the algebra

\[
\mathbb H_k\big/\langle p-p(\lambda):p\in \mathcal P^W\rangle.
\tag{F.54}\label{eq:F.54}
\]

This algebra is finite-dimensional: the polynomial algebra is finite of
rank \(N!\) over the symmetric polynomial algebra, and the PBW factor
contributes another \(N!\). Its dimension is at most \((N!)^2\). The
image of \eqref{eq:F.54} in a physical fiber is a finite-dimensional star-algebra
of bounded operators and hence is a finite-dimensional \(C^*\)-algebra.
The fiber is therefore an orthogonal sum of finite-dimensional
irreducible modules, with arbitrary Hilbert multiplicities.

Spherical cyclicity passes to almost every fiber. On a fixed band
enumerate the PBW monomials as a countable algebraic spanning family
\(h_1,h_2,\ldots\), using the same symbols for their bounded actions on
that band. Form the bounded positive decomposable operator

\[
S=\sum_{j\ge1}\frac{2^{-j}}{1+\|h_j\|^2}\,h_j e h_j^*.
\tag{F.55}\label{eq:F.55}
\]

Its kernel is the orthogonal complement of the Hecke translates of the
spherical subspace, and is zero by Section F.6. Functional calculus for
decomposable positive operators implies that its fiber kernels are zero
almost everywhere. In each fiber the same positive sum detects the span
of the Hecke translates of the spherical vectors. Every irreducible
summand must therefore have a nonzero spherical vector.

We identify each such irreducible factor by an explicit injection into
\(E(\lambda)\). Let \(V\) be such a finite-dimensional irreducible
factor, let \(d_\xi\) denote its polynomial generator, and choose a
nonzero \(W\)-invariant linear functional \(\ell\in V^*\). Define

\[
f_v(x)=\ell\bigl(e^{d_x}v\bigr),
\qquad
d_x=\sum_i x_i d_{e_i}.
\tag{F.56}\label{eq:F.56}
\]

The commuting finite matrices make \(f_v\) an entire
exponential-polynomial. Its central character gives

\[
p(\partial)f_v=p(\lambda)f_v
\qquad(p\in \mathcal P^W),
\]

so \(f_v\in E(\lambda)\). Polynomial-generator intertwining is
immediate:

\[
f_{d_\xi v}=\partial_\xi f_v.
\tag{F.57}\label{eq:F.57}
\]

For a simple root \(\alpha\), put \(s_\alpha=r_\alpha\). The cross
relation implies the exponential identity

\[
e^{d_x}s_\alpha
=s_\alpha e^{d_{s_\alpha x}}
 +k\int_0^{\alpha\cdot x}e^{d_{x-t\alpha}}\,dt.
\tag{F.58}\label{eq:F.58}
\]

One verifies it by differentiating the standard Duhamel expression for
two commuting exponentials and using
\(s_\alpha d_\xi-d_{s_\alpha\xi}s_\alpha=k(\xi,\alpha)\). Applying the
invariant functional \(\ell\) yields

\[
f_{s_\alpha v}(x)
=f_v(s_\alpha x)
 +k\int_0^{\alpha\cdot x}f_v(x-t\alpha)\,dt
=Q(s_\alpha,k)f_v(x).
\tag{F.59}\label{eq:F.59}
\]

Thus \(v\mapsto f_v\) is a nonzero Hecke-module map into the eigenspace
representation \(E(\lambda)\); it is nonzero because \(f_v(0)=\ell(v)\).
Irreducibility makes it injective.

The uniqueness of the irreducible submodule of \(E(\lambda)\) holds for
singular parameters as well. Theorem 1.2 of \cite{HeckmanOpdam} gives uniqueness of
the physical invariant solution for every parameter, and the propagation
map \cite[equation (2.6)]{HeckmanOpdam} is injective and intertwines the
integral-reflection action with ordinary permutations. Thus the
integral-reflection invariant subspace of \(E(\lambda)\) is
one-dimensional, including singular parameters. Every nonzero vector in
a nonzero submodule is an analytic exponential-polynomial, so some
polynomial derivative has a nonzero value at the origin. Every integral
reflection preserves evaluation at the origin. Averaging that derivative
therefore gives a nonzero spherical vector. Every nonzero submodule
consequently contains the unique spherical line. The submodule it
generates is irreducible and is the unique irreducible submodule
\(U(\lambda,k)\).

It follows that every physical irreducible factor is \(U(\lambda,k)\),
with a positive inner product transported from that factor.

Assemble the representations on the disjoint energy strips from \eqref{eq:F.41}.
Borel representatives \(\lambda\) and string partitions can be chosen
because the invariant map is finite and proper and there are finitely
many residual strata. The multiplicity spaces carry the identity
representation of \(W\).

On each strip the quadratic identity \eqref{eq:F.27} gives
\(\mathscr H_k=-\sum_iD_i^2\). Consequently the physical energy on a
central fiber is \(-\sum_i\lambda_i^2\), which is \eqref{eq:F.7}. The joint
spectral representation therefore gives the isometry \eqref{eq:F.6} and the
spectral-projection identity \eqref{eq:F.8}. This proves Theorem F.1. \(\square\)

\subsection{F.10. The sharp two-species
inequality}\label{f.10.-the-sharp-two-species-inequality}

\textbf{Corollary F.2.} Let \(N=n+m\ge1\), with \(n\ge m\ge0\), and let
\(u\in H^1(\mathbb R^N)\) be normalized and separately antisymmetric in
the first \(n\) and last \(m\) coordinates. Define

\[
T[u]=\frac12\sum_{i=1}^N\|\partial_i u\|_2^2,\qquad
D[u]=\sum_{i=1}^n\sum_{j=n+1}^N
\int\delta(x_i-x_j)|u(x)|^2\,dx.
\tag{F.60}\label{eq:F.60}
\]

For every \(a\ge0\),

\[
T[u]-aD[u]\ge-\frac{a^2m}{4},
\tag{F.61}\label{eq:F.61}
\]

and

\[
D[u]^2\le mT[u].
\tag{F.62}\label{eq:F.62}
\]

\textbf{Proof.} For \(a>0\), apply Theorem F.1 with \(k=-a\). The
\(W\)-type inclusion \eqref{eq:S.8} and the alternating projection for
\(S_n\times S_m\) exclude every string block of size at least three and
permit at most \(m\) blocks of size two. Explicitly, a block containing
two labels of the same species is fixed by an odd same-species
transposition, so its alternating projection vanishes. Every surviving
dimer must use one label of each species. This argument applies to the
induced block permutation module and hence to its finite-group
subquotients, including at coincident string centers.

Each surviving dimer contributes \(-a^2/2\) to \eqref{eq:F.7}, while each kinetic
center contribution is nonnegative. Thus

\[
\varepsilon(q,\nu)\ge-\frac{a^2m}{2}
\tag{F.63}\label{eq:F.63}
\]

on every surviving physical fiber. The spectral-projection identity
transfers this lower bound to the separately alternating sector.
Same-species contact traces vanish on that sector, so

\[
\frac12q_{-a}[u]=T[u]-aD[u].
\]

The spectral lower bound holds on the full closed form domain and proves
\eqref{eq:F.61}. The case \(a=0\) is immediate. If \(m>0\), maximize
\(aD[u]-a^2m/4\) over \(a\ge0\) to obtain \(D[u]^2/m\), proving \eqref{eq:F.62}.
If \(m=0\), then \(D[u]=0\). \(\square\)

\section{G. Direct sharp certificates for one minority particle
and for four balanced
particles}\label{appendix-g.-direct-sharp-certificates-for-one-minority-particle-and-for-four-balanced-particles}

This appendix gives direct proofs of the sharp contact inequality in
every population sector \((n,1)\) and in the sector \((2,2)\). The
proofs use explicit positive threshold solutions and are independent of
the spectral reduction.

For \(n\geq m\), let \(\psi\in H^1(\mathbb R^{n+m})\) be antisymmetric
separately in \(x_1,\ldots,x_n\) and \(y_1,\ldots,y_m\), and write

\[
T[\psi]=\frac12\int\left(\sum_{i=1}^n|\partial_{x_i}\psi|^2
+\sum_{j=1}^m|\partial_{y_j}\psi|^2\right),
\qquad
D[\psi]=\sum_{i=1}^n\sum_{j=1}^m
\int\delta(x_i-y_j)|\psi|^2.
\tag{G.1}\label{eq:G.1}
\]

We prove, in the stated sectors and for every \(a\geq0\),

\[
T[\psi]-aD[\psi]\geq-\frac{a^2m}{4}\|\psi\|_2^2.
\tag{G.2}\label{eq:G.2}
\]

For normalized states, optimization over \(a\) gives the equivalent
sharp inequality

\[
D[\psi]^2\leq mT[\psi].
\tag{G.3}\label{eq:G.3}
\]

\subsection{G.1. An arbitrary number of majority particles and one
minority
particle}\label{g.1.-an-arbitrary-number-of-majority-particles-and-one-minority-particle}

Assume \(m=1\), and denote the minority coordinate by \(y\). The case
\(a=0\) is immediate, so put \(\gamma=a/2>0\). Restrict to the ordered
chamber

\[
\Omega_n=\{(x,y)\in\mathbb R^{n+1}:x_1<\cdots<x_n\},
\qquad r_i=x_i-y.
\]

Define real functions on the line by

\[
f_0(r)=e^{-\gamma|r|},
\qquad
f_k(r)=\int_0^r f_{k-1}(t)\,dt\quad(k\geq1),
\tag{G.4}\label{eq:G.4}
\]

where the integral has its usual signed orientation for \(r<0\). Set

\[
h_n(x,y)=\det\bigl[f_{k-1}(r_i)\bigr]_{i,k=1}^n.
\tag{G.5}\label{eq:G.5}
\]

\subsubsection{Strict positivity}\label{strict-positivity}

For every \(k\geq1\) and every real \(r\),

\[
g_k(r):=\frac{f_k(r)}{f_0(r)}
=\frac1{(k-1)!}\int_0^r t^{k-1}e^{\gamma|t|}\,dt.
\tag{G.6}\label{eq:G.6}
\]

To verify this identity, work first on either open half-line and put
\(b=f_0'/f_0\), which is constant there. Induction using \eqref{eq:G.4} and the
values at zero gives \(f_{k-1}-bf_k=r^{k-1}/(k-1)!\). Differentiating
\(f_k/f_0\), integrating from zero, and using continuity proves \eqref{eq:G.6} on
the whole line. In particular, each \(g_k\) is continuously
differentiable across zero.

Together with \(g_0=1\), these functions form a strict Chebyshev system.
Indeed, a nonzero real linear combination
\(F=c_0+\sum_{k=1}^{n-1}c_kg_k\) satisfies

\[
F'(r)=e^{\gamma|r|}
\sum_{k=1}^{n-1}\frac{c_k}{(k-1)!}r^{k-1}.
\tag{G.7}\label{eq:G.7}
\]

Unless \(F\) is a nonzero constant, its derivative has at most \(n-2\)
distinct zeros. Rolle's theorem therefore excludes \(n\) distinct zeros
of \(F\). It follows that the real determinant \(\det[g_{k-1}(r_i)]\)
never vanishes when \(r_1<\cdots<r_n\).

Its sign is constant on this connected ordered set. To identify the
sign, take \(r_i=\varepsilon s_i\), with fixed \(0<s_1<\cdots<s_n\), and
let \(\varepsilon\downarrow0\). Formula \eqref{eq:G.6} yields

\[
\det[g_{k-1}(\varepsilon s_i)]_{i,k=1}^n
=\frac{\varepsilon^{n(n-1)/2}}{\prod_{k=0}^{n-1}k!}
\prod_{i<j}(s_j-s_i)
+O\!\left(\varepsilon^{n(n-1)/2+1}\right)>0
\tag{G.8}\label{eq:G.8}
\]

for sufficiently small \(\varepsilon\). Factoring the positive
\(f_0(r_i)\) from each row now proves \(h_n>0\) throughout \(\Omega_n\).
This includes all interior contact planes \(x_i=y\). The function
vanishes whenever two majority coordinates coincide, because the
corresponding determinant rows agree.

\subsubsection{The distributional threshold
equation}\label{the-distributional-threshold-equation}

For a translation-invariant function of \(r_1,\ldots,r_n\), put
\(S=\sum_i\partial_{r_i}\). The physical kinetic differential expression
satisfies

\[
\frac12\left(\sum_{i=1}^n\partial_{x_i}^2+\partial_y^2\right)
=\frac12\left(\sum_{i=1}^n\partial_{r_i}^2+S^2\right).
\tag{G.9}\label{eq:G.9}
\]

Write \(\mathcal D[u_0,\ldots,u_{n-1}]\) for the determinant with
entries \(u_{k-1}(r_i)\). A simultaneous derivative differentiates one
column at a time. Since \(f_k'=f_{k-1}\) for \(k\geq1\), every such term
except the first has repeated columns. For \(n\geq2\), this gives

\[
\begin{aligned}
Sh_n
&=\mathcal D[f_0',f_1,f_2,\ldots],\\
S^2h_n
&=\mathcal D[f_0'',f_1,f_2,\ldots]
+\mathcal D[f_0',f_0,f_2,\ldots],\\
\sum_i\partial_{r_i}^2h_n
&=\mathcal D[f_0'',f_1,f_2,\ldots]
+\mathcal D[f_0,f_0',f_2,\ldots].
\end{aligned}
\tag{G.10}\label{eq:G.10}
\]

The last two determinants cancel when the last two lines are added. For
\(n=1\), the resulting identity follows directly. All these calculations
are valid in distributions: the functions \(f_k\) are locally Lipschitz,
their first-derivative recurrence holds globally, and the only delta
term is

\[
f_0''=\gamma^2f_0-2\gamma\delta_0.
\tag{G.11}\label{eq:G.11}
\]

Let \(C_{i1}\) be the cofactor of the first-column entry in row \(i\) of
\eqref{eq:G.5}. At \(r_i=0\), that row is \((1,0,\ldots,0)\), so \(C_{i1}=h_n\)
on the contact plane. Expanding the first column after \eqref{eq:G.10}--\eqref{eq:G.11}
therefore proves

\[
\left[-\frac12\Delta-a\sum_{i=1}^n\delta(x_i-y)\right]h_n
=-\gamma^2h_n
\quad\text{in distributions on }\Omega_n.
\tag{G.12}\label{eq:G.12}
\]

Distinct contact planes cannot meet in the interior of \(\Omega_n\): an
equality \(x_i=y=x_j\), with \(i\ne j\), lies on the collision-Dirichlet
boundary. The determinant calculation introduces no higher-codimension
interaction.

\subsubsection{Ground-state representation and form
closure}\label{ground-state-representation-and-form-closure}

Take \(\varphi\in C_c^\infty(\Omega_n)\). On its compact support,
\(h_n\) is locally Lipschitz and bounded below by a positive constant.
Testing \eqref{eq:G.12} with \(|\varphi|^2/h_n\) and expanding the gradient gives

\[
\begin{aligned}
\frac12\int_{\Omega_n}|\nabla\varphi|^2
&-a\sum_i\int_{\Omega_n}\delta(x_i-y)|\varphi|^2
+\gamma^2\int_{\Omega_n}|\varphi|^2\\
&=\frac12\int_{\Omega_n}h_n^2
\left|\nabla\left(\frac{\varphi}{h_n}\right)\right|^2
\geq0.
\end{aligned}
\tag{G.13}\label{eq:G.13}
\]

The weak test is admissible by compactly supported \(H^1\) approximation
and the hyperplane trace estimate. The identity is valid for complex
\(\varphi\), with real parts taken in the cross term.

The chamber \(\Omega_n\) is a polyhedral Lipschitz domain, and
\(C_c^\infty(\Omega_n)\) is dense in \(H_0^1(\Omega_n)\). Each contact
form is continuous in the \(H^1\) norm: zero extension from
\(H_0^1(\Omega_n)\) belongs to \(H^1(\mathbb R^{n+1})\), where the usual
hyperplane trace inequality applies. Thus the inequality in \eqref{eq:G.13}
extends to the entire chamber form domain. No convergence of its
weighted right-hand side is required.

The restriction of an antisymmetric \(H^1\) function has zero trace on
every majority-collision wall, and hence belongs to \(H_0^1(\Omega_n)\).
Its full-space norm, kinetic energy, and summed contact form are \(n!\)
times their chamber values. Multiplication of \eqref{eq:G.13} by \(n!\) proves
\eqref{eq:G.2} with \(m=1\). Optimization in \(a\) proves \eqref{eq:G.3}.

\subsection{G.2. Two particles of each
species}\label{g.2.-two-particles-of-each-species}

Let \(n=m=2\), \(\gamma=a/2>0\), and work on
\(\Omega_{2,2}=\{x_1<x_2,\ y_1<y_2\}\). Away from contacts, list all
coordinates in increasing order as \(z_1<z_2<z_3<z_4\), and let
\(\omega\) record their species in this order. Define dimensionless gaps
by

\[
u=\gamma(z_2-z_1),\qquad
v=\gamma(z_3-z_2),\qquad
w=\gamma(z_4-z_3),\qquad
S=u+w,\quad P=uw.
\tag{G.14}\label{eq:G.14}
\]

Put

\[
\begin{aligned}
A(u,v,w)&=Pe^{-S-2v},\\
C(u,v,w)&=\frac{e^{-S}}2
\left[(S-1)(1-e^{-2v})+2v\right],\\
B(u,v,w)&=A(u,v,w)+C(u,v,w),
\end{aligned}
\tag{G.15}\label{eq:G.15}
\]

and define

\[
h(x,y)=
\begin{cases}
A(u,v,w),&\omega\in\{\mathrm{XXYY},\mathrm{YYXX}\},\\
B(u,v,w),&\omega\in\{\mathrm{XYXY},\mathrm{YXYX}\},\\
C(u,v,w),&\omega\in\{\mathrm{XYYX},\mathrm{YXXY}\}.
\end{cases}
\tag{G.16}\label{eq:G.16}
\]

\subsubsection{Positivity and
continuity}\label{positivity-and-continuity}

The function \(A\) is positive for strictly positive gaps. For \(C\),
the identity

\[
2e^SC
=S(1-e^{-2v})+\left[2v-(1-e^{-2v})\right]>0
\tag{G.17}\label{eq:G.17}
\]

follows from \(v>0\) and \(1-e^{-2v}<2v\); it remains strict when
\(S=0\). Thus all three functions are positive in their open ordering
regions. The two independent continuity conditions are

\[
A(u,0,w)=B(u,0,w),
\qquad
B(0,v,w)=C(0,v,w).
\tag{G.18}\label{eq:G.18}
\]

They follow immediately from \eqref{eq:G.15}. Exchanging the species and
reversing the coordinate order, which interchanges \(u\) and \(w\),
gives every other unlike-contact face. Equations \eqref{eq:G.15}--\eqref{eq:G.18} define a
continuous, locally Lipschitz function on \(\Omega_{2,2}\). Its values
on all interior contact faces, including intersections of two disjoint
contacts, are positive.

On the same-species faces, \(A\) vanishes when \(u=0\) or \(w=0\), and
\(C\) vanishes when \(v=0\). By continuity this gives zero trace on the
entire boundary of \(\Omega_{2,2}\).

\subsubsection{Bulk equation and contact
jumps}\label{bulk-equation-and-contact-jumps}

For a function of the dimensionless gaps,

\[
\frac12\Delta
=\gamma^2\mathcal L,
\qquad
\mathcal L=
\partial_u^2+\partial_v^2+\partial_w^2
-\partial_u\partial_v-\partial_v\partial_w.
\tag{G.19}\label{eq:G.19}
\]

Differentiation of \eqref{eq:G.15} gives

\[
\mathcal L A=2A,
\qquad
\mathcal L B=2B,
\qquad
\mathcal L C=2C.
\tag{G.20}\label{eq:G.20}
\]

For example, expand \(2C\) as \(e^{-S}(S+2v-1)+e^{-S-2v}(1-S)\); each
summand separately has eigenvalue two under \(\mathcal L\), as does
\(Pe^{-S-2v}\).

Introduce the dimensionless inward pair-relative derivatives

\[
\mathscr D_1=\partial_u-\frac12\partial_v,
\qquad
\mathscr D_2=\partial_v-\frac12(\partial_u+\partial_w),
\qquad
\mathscr D_3=\partial_w-\frac12\partial_v.
\tag{G.21}\label{eq:G.21}
\]

At the face \(z_i=z_{i+1}\), the physical inward derivative at fixed
pair midpoint and fixed other coordinates is \(\gamma\mathscr D_i\). The
jump of the labeled pair-relative derivative across this face is the sum
of the inward derivatives from its two ordering regions. By the
symmetries used for continuity, all unlike-contact jumps reduce to

\[
\begin{aligned}
\left.(\mathscr D_2A+\mathscr D_2B)\right|_{v=0}
&=-2A(u,0,w),\\
\left.(\mathscr D_1B+\mathscr D_1C)\right|_{u=0}
&=-2B(0,v,w).
\end{aligned}
\tag{G.22}\label{eq:G.22}
\]

These identities follow directly from \eqref{eq:G.15}. In the first, one may use
\(\mathscr D_2A|_{v=0}=e^{-S}(-P-S/2)\) and
\(\mathscr D_2C|_{v=0}=Se^{-S}\). In the second,
\(\mathscr D_1A|_{u=0}=we^{-w-2v}\) and
\(2\mathscr D_1C|_{u=0}=e^{-w}(1-w-e^{-2v}-2v)\).

After restoring the factor \(\gamma\), \eqref{eq:G.22} gives the physical jump
\(-2\gamma h=-ah\) at every unlike contact. Together with \eqref{eq:G.20}, this
proves

\[
\left[-\frac12\Delta-a\sum_{i,j=1}^2\delta(x_i-y_j)\right]h
=-2\gamma^2h
=-\frac{a^2}{2}h
\quad\text{on }\Omega_{2,2}
\tag{G.23}\label{eq:G.23}
\]

in distributions. A continuous, piecewise smooth function with finite
first-derivative jumps contributes only hypersurface measures under its
second distributional derivatives. Thus intersections of contact faces
introduce no additional interaction term.

Apply the ground-state identity \eqref{eq:G.13} with this \(h\) and with
\(\gamma^2\) replaced by \(2\gamma^2\). The same collision-Dirichlet
density and trace argument extends the inequality to
\(H_0^1(\Omega_{2,2})\). The full-space forms are \(2!2!\) times the
chamber forms, so \eqref{eq:G.2} follows for \((n,m)=(2,2)\). The case \(a=0\) is
immediate, and optimization again gives \eqref{eq:G.3}.

\subsection{G.3. Sharpness}\label{g.3.-sharpness}

For \(a>0\), the normalized two-body relative ground state is

\[
\phi_a(r)=\sqrt{a/2}\,e^{-a|r|/2},
\qquad
\left[-\partial_r^2-a\delta(r)\right]\phi_a
=-\frac{a^2}{4}\phi_a.
\tag{G.24}\label{eq:G.24}
\]

For \((n,1)\), use one such dimer and \(n-1\) unpaired majority
particles. For \((2,2)\), use two dimers. Cut off each relative wave
function smoothly at increasing distance and put every dimer center and
every unpaired particle into an increasingly broad smooth packet. Choose
their one-particle supports in mutually separated cells and
antisymmetrize separately in the species. The exchange terms have
disjoint supports, unwanted contacts vanish, and the energy is additive.
The relative-cutoff errors and all center and spectator kinetic energies
tend to zero.

Consequently, in every sector treated here,

\[
\inf_{\substack{\psi\in H^1,\ \|\psi\|_2=1\\
\psi\ \mathrm{separately\ antisymmetric}}}
\bigl(T[\psi]-aD[\psi]\bigr)
=-\frac{a^2m}{4}.
\tag{G.25}\label{eq:G.25}
\]

At \(a=0\), the same equality follows by using arbitrarily broad,
mutually separated free packets.

For the same trial sequence at any fixed \(a>0\),

\[
T[\psi]\longrightarrow\frac{ma^2}{4},
\qquad
D[\psi]\longrightarrow\frac{ma}{2},
\qquad
\frac{D[\psi]^2}{T[\psi]}\longrightarrow m.
\tag{G.26}\label{eq:G.26}
\]

Thus the contact constants in \eqref{eq:G.3} are sharp as well.

\section{Verification materials}
The supporting archive contains the source of this manuscript and a
reproducible set of symbolic and numerical spot checks for selected
identities and finite-particle certificates. All arguments needed for
the main theorem are included in the paper. The checks are not a
formal verification of the theorem. This manuscript has not been peer
reviewed.

\paragraph{Lean formalization.}
The accompanying \href{https://github.com/HandsomeSteven666/ma-yang-ground-state-scaling/blob/56df134b2257999ad10404914ee6d9bbca3457cd/lean/MaYang/MainTheorem.lean}{Lean 4 development}
proves the fixed-total-spin scaling limit, the free and fully polarized
values, both strong-coupling endpoints, and the sharp finite-system
attractive lower bound by a variational route. It does not formalize
the separate spectral construction in Appendix~F.

\end{document}